\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype}
\definecolor{ink}{HTML}{122F41}
\definecolor{teal}{HTML}{006B63}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Arithmetic Tensor Geometry of Neural Representations: Precision, Stability, and Information Loss}]{hyperref}
\hypersetup{pdfauthor={Zhongpai Gao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{teal}\bfseries #1}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\eps}{\varepsilon}

\newcommand{\grid}{\mathcal E_{\mathrm{grid}}}
\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{teal}T4\quad / \quad PRECISION AND REPRESENTATION}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{teal}4 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\noindent{\LARGE\bfseries\color{ink}Arithmetic Tensor Geometry of Neural Representations\par}
\vspace{5pt}
\noindent{\Large\bfseries\color{ink}Precision, Stability, and Information Loss\par}
\vspace{4pt}
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\noindent\textbf{Abstract.}
Can a network save a channel by storing its coefficients modulo a
power of two? This modular rank problem concerns a Walsh transform of
the pairwise products of two Gaussian inputs. A network may permute outputs and add arbitrary
integer multiples of the modulus at no cost. For $d=4^n$ and full
input, exact recovery still requires $d$ channels with $b\ge n$
fractional bits and $q\ge\max(1,n-1)$ integer bits. With $B\ge n+1$ freely
allocated bits, the most permissive choice is $q=1$. At $d=64$ the exact
width is then 63 or 64. In general it lies between $(4/5-o(1))d$
and $d$. We know no construction that saves a channel.
The proof counts which directions can disappear on several output
lines while the same matrices serve every line. We also bound the
gain achievable with partial observations and a finite register.

\section{Can precision replace width?}
A prediction head combines two four-dimensional feature vectors into sixteen scores. Each score adds four signed products and divides by two. The coefficients
are $0$ or $\pm1/2$. The head places the scores in a square. A channel can share a coefficient matrix across the square or a factor along each row and column.
\par Store each coefficient in two bits by doubling it and keeping the remainder modulo four. The integers $-1$ and $3$ now look identical. A model can use
$3/2$ in place of $-1/2$ and correct the difference before prediction. We charge only for the residue and allow this correction for free. Can it save a
channel? For the four-dimensional Walsh example it still takes four channels, even if the model can reorder the outputs.
\lead{Why a single line can mislead.}
Adding multiples of the modulus can make previously independent
matrices dependent. In the cyclic layout of Section~\ref{sec:recovery},
a single lift makes each row and each column linearly dependent.
Yet the matrices used to realize one saving must also work on all
parallel lines. For that layout, three lines already force full
width. For an arbitrary layout the count on every line can fall
to 58 at $d=64$. Can those apparent savings coexist?

\lead{The main result.}
Theorem~\ref{thm:sixty} on page~\pageref{thm:sixty} rules out every width through 62.
If the second bank alone carries a matrix on a single shift, its
column space must contain an axis for every active row.
Comparing two lines limits how many channels can be spared for that
purpose. The last possible saving, from 64 to 63, remains open.

\lead{Two ways to read the paper.}
For exact recovery, start with pages 2--5. Follow the proof in
Section~\ref{sec:weighted}, using the binary test in
Section~\ref{sec:recovery} and the support count in Section~\ref{sec:merge}.
For prediction error, Theorem~\ref{joint} measures improvement over
zero. Sections 5--9 prove and interpret the gain bounds.
Sections 11 and 13 ask how much error remains near exact recovery.
\clearpage
\section{What is charged?}\label{sec:model}
Let $N=d^2$, let $x,y$ be independent standard Gaussian vectors in
$\R^d$, and put $F_Y(x,y)_{kl}=\sum_{i,j}Y_{ij,kl}x_i y_j$.
For an orthogonal $N$ by $N$ target $U$, use the product isometry
of \cite[Appendix~B]{tg}. It holds for any real coefficient table, so
our loss is $\norm{U-Y}_F^2/N$. All logarithms are to base two
unless marked $\ln$.

\lead{Width $W$.}
The raw table must have the two-route form
\begin{equation}\label{routes}
 X_{ij,kl}=\sum_{\nu=1}^m A^\nu_{ij}B^\nu_{kl}
          +\sum_{\nu=1}^v C^\nu_{il}D^\nu_{jk},\qquad m+v\le W.
\end{equation}
Real factors have no individual bounds. The two cuts charge
partial transpose rank on the raw table, as in T3~\cite[Section~3]{routing}.

\lead{Precision $(b,q)$.}
For integers $b\ge0,q\ge1$ the returned table is
\begin{equation}\label{grid}
 2^bX\in\Z^{N\times N},\qquad Y=(X+2^q Z)\Pi,\quad
 Z\in\Z^{N\times N}.
\end{equation}
Unless labels are fixed, $\Pi$ freely permutes columns. Each residue
costs $b+q$ bits. Neither the target-dependent lift $Z$ nor intermediate
arithmetic is charged. Set $Z=0$ for the no-wrap model. The grid acts
on coefficients before evaluation on real samples.

\lead{Observation $K$.}
The delivered $F_Y$ must factor through at most $K$ linear readings
of $(x,y)$, $0\le K\le 2d$. We charge intrinsic rank and omit
implementation costs. A rotation after the grid cannot change
the final coefficients for free. T3's real model also allows mixed
quadratic terms after a learned input map.

\lead{Objective.}
Write $E_U(K,W;b,q)$ for the infimum normalized squared error,
$G_U=1-E_U$ for the improvement over zero, and
\begin{equation}\label{objective}
 \boxed{\displaystyle E_U^*(K,W,B)=
 \min_{b+q\le B} E_U(K,W;b,q),\qquad G_U^*=1-E_U^*.}
\end{equation}
A superscript $0$ denotes no wrap. In \cite[Theorems~9 and~15]{tg}
two requests share a layout and $B$ counts training memory. Here
one target chooses the layout and pays per coefficient.

\lead{Why one integer bit suffices.}
Any allowed split can be simulated with $(B-1,1)$. Keep $X,\Pi$
and replace $Z$ by $2^{q-1}Z$. The grid only gets finer, and the
returned table and observation rank stay fixed. Since the new split
is feasible, $E_U^*(K,W,B)=E_U(K,W;B-1,1)$. This reduction depends
on leaving the lift uncharged.
\clearpage
\section{The observation ceiling}
Let $M_t$ be the $d$ by $d$ reshape of column $t$ of $Y$.
Write $P$ for the span of the column spaces of all $M_t$ and
$Q$ for the span of their row spaces.
\begin{prop}[Exact observation cost]\label{obs}
The least number of linear readings is $\dim P+\dim Q$.
Consequently for any orthogonal target,
\[
 G_U^*(K,W,B)\le H_K:=
 \frac{\lfloor K/2\rfloor\lceil K/2\rceil}{d^2}.
\]
The same bound holds without a precision restriction.
\end{prop}
\begin{proof}
Reading the projections of $x$ onto $P$ and $y$ onto $Q$ suffices.
Conversely, any vector $(u,v)$ in the measurement kernel leaves
every output unchanged along its translates. This remains true for
almost-sure decoding since translations preserve Gaussian null sets,
and a polynomial equality almost everywhere holds everywhere.
The linear coefficient of translation is
$u^\top M_t y+x^\top M_t v$. Its vanishing puts $(u,v)$ in
$P^\perp\oplus Q^\perp$. This proves necessity by rank-nullity.
Every column of $Y$ lies in $P\otimes Q$. Projecting all the columns
of $U$ there retains exactly $\dim P\dim Q$ units of energy by
orthogonality. The largest product of two nonnegative integers with
sum at most $K$ is $\lfloor K/2\rfloor\lceil K/2\rceil$.
\end{proof}

\lead{An exact benchmark.}
For $S_{ij,kl}=\mathbf1_{i=l}\mathbf1_{j=k}$ one second-bank
channel suffices at every $B\ge1$ and $W\ge1$. Restrict $i$ to
$\lfloor K/2\rfloor$ coordinates and $j$ to $\lceil K/2\rceil$.
The resulting two indicator factors attain $H_K$, even without
wrapping. For $K\le1$ or $W=0$ the optimum gain is zero for all
orthogonal targets, since nonzero lift entries alone have magnitude
at least two.

\lead{A universal grid test.}
With $\delta=2^{-b}$, entrywise nearest-grid error gives
\[
 E_U(K,W;b,q)\ \ge\
 \max\left\{1-H_K,\frac1N\sum_{ij,kl}
       \operatorname{dist}(U_{ij,kl},\delta\Z)^2\right\}.
\]
If $\max |U_{ij,kl}|\le\delta/2$, zero is optimal. This includes
ties. With $K=2d$ and $W\ge N$, nearest-grid rounding is feasible
by using one first-bank channel per output.

\lead{Why the target matters.}
The benchmark has unit entries on its support. The next target
has the same column Gram matrix but spends the energy of each
column on $d$ coordinates. Hence no nontrivial formula depending
only on the three budgets and $d$ can give every target's error.
\clearpage
\section{The joint law for Walsh outputs}\label{sec:walsh}
Take $D=2^n$, $n\ge1$, $d=D^2$, and $\mathcal G=\mathbb F_2^n$.
Each index has two digits in $\mathcal G$. The task from T3 is
\begin{equation}\label{walsh}
 U_{(a,u)(c,e),(t,\alpha)(s,\beta)}
 =D^{-1}\mathbf1_{a+c=s,\ u+e=t}(-1)^{c\cdot\beta+u\cdot\alpha}.
\end{equation}
We use the Walsh basis of \cite[Section~8]{routing}, with input
digit $u$ to avoid confusion with the fractional precision $b$.
Each column is a signed permutation divided by $D$ when reshaped.

\begin{theorem}[Three budgets]\label{joint}
Allow arbitrary output permutations and optimize the register at $(b,q)=(B-1,1)$. For $B\le n$ one has
$E_U^*=1$. For $B\ge n+1$, put $A_K=\lfloor K/2\rfloor$,
$C_K=\lceil K/2\rceil$ and $M=\min\{H_K,W/d\}$. Then
\begin{equation}\label{gain}
 \tfrac14 M\ \le\ G_U^*(K,W,B)\
 \le\ \min\{H_K,C(1+B/\log d)W/d\}
\end{equation}
for an absolute constant $C$. In particular $G_U^*\asymp M$
uniformly for $n+1\le B=O(\log d)$. The same assertions hold
for prescribed $b\ge n$, $q\ge1$ with $B=b+q$.
For $B\ge n+1$, $W\ge\lceil A_K/D\rceil\lceil C_K/D\rceil$ suffices for $G_U^*=H_K$.
Without wrapping and for $B\ge n+1$,
\begin{equation}\label{resid}
 \max\{1-H_K,(1-W/d)_+\}\le E_U^{*,0}
 \le 1-H_K+(1-W/d)_+.
\end{equation}
At $K=2d$ the no-wrap error equals $(1-W/d)_+$.
\end{theorem}

\lead{Reading the bounds.}
Equation~\eqref{gain} quantifies small gains over zero prediction.
Only \eqref{resid} controls small residual errors within a factor of
two. The modular gain bound can be trivial well before $W=d$.

\begin{proof}[Proof of Theorem~\ref{joint} except for the modular converse]
The grid test applies for $b<n$. Otherwise use $b=n$ or finer.
One channel per pair $(u,c)$ returns the product
\[
 D^{-1}(-1)^{c\cdot\beta}x_{s+c,u}\,
             (-1)^{u\cdot\alpha} y_{c,t+u}.
\]
The sum gives \eqref{walsh}. Each channel accounts for a disjoint
block of $D$ by $D$ input pairs, hence $1/d$ of normalized energy.
Restricting either input to selected coordinates preserves the channel
form. Every retained input pair contributes $1/d^2$ by orthogonality.
\clearpage
Fill $A_K$ coordinates of $x$ one $u$-block at a time, and $C_K$
coordinates of $y$ one $c$-block at a time. This proves the stated
sufficiency for attaining $H_K$. Discarding up to $(d-W)_+$ whole
channels from the complete list loses at most $(1-W/d)_+$, proving
the upper bound in \eqref{resid}. For $K\le2D$ one channel already
suffices. For $K>2D$, put $p=\lfloor K/(2D)\rfloor$.
Taking $p$ full blocks on each side and $\min\{p^2,W\}$ of their
channels retains $\min\{p^2,W\}/d$. Since $p\ge K/(4D)$, this
proves the lower bound in \eqref{gain}.

Without lifts, every feasible table is a competitor in
\cite[Theorem~8.1]{routing}. That model permits the identity
input map, zero bias and the same permutation, with total width
at most $W$. Its full-input gain is $\min(1,W/d)$, so the same
ceiling holds after restricting readings and precision. Combine
this with Proposition~\ref{obs} to obtain the lower error bound
in \eqref{resid}. A modular lift need not respect that real width.
Section~\ref{sec:split} proves the modular converse.
\end{proof}

\subsection{Can all lines save a channel at once?}
In \eqref{walsh}, each output matrix has one entry per row. Its
\emph{shift} tells us where the entries are. Its \emph{character}
tells us the signs. A permutation may move the matrices anywhere
in the output square, but can never reuse a shift--character pair.

\begin{theorem}[Shared width]\label{thm:sixty}
Allow arbitrary permutations and lifts with $b\ge n$ and $K=2d$.
Write $W_{\rm ex}$ for the least exact width.
\begin{enumerate}
\item At $d=64$ and $q=1$,
\[
                         \boxed{63\le W_{\rm ex}\le64.}
\]
This also holds with a freely split budget $B\ge4$.
\item For $1\le q\le n-2$, put $p=n+q$, $R_0=\sum_{j<p}\binom{2n}{j}$
and $H=\sum_{j=0}^{n-q-1}\binom{2n-1}{j}$.
For every integer $2\le s\le d$,
\[
 d-W_{\rm ex}\le
 \left\lfloor\frac{H(s^2-s)R_0}{s^2R_0-d+H}\right\rfloor .
\]
At $q=1$ this gives $W_{\rm ex}\ge(4/5-o(1))d$ as $n\to\infty$.
\end{enumerate}
\end{theorem}

\lead{A picture of the constraint.}
Fix the second output index $l$ and vary $k$. The line sees
the same matrix space $\mathcal A=\operatorname{span}\{A^\nu\}$
as every other line. Its extra directions must lie in
$V_l=\operatorname{span}\{C^\nu_{:l}\}$.
\[
\begin{array}{c|c|c}
 \text{selected lines}&\text{common matrices}&
             \text{possible columns after cancellation}\\ \hline
 l_1 & \mathcal A & V_{l_1}\\
 l_2 & \mathcal A & V_{l_2}\\ \hline
 l_1,\ l_2 & \dim\mathcal A\le m & \dim(V_{l_1}+V_{l_2})\le2v
\end{array}
\]
The first budget is paid once. The second can grow with the number
of lines. Section~\ref{sec:weighted} turns this asymmetry into a
bound valid for every assignment of the outputs.
\clearpage
\lead{Reading the exact-width proof.}
The four steps below separate what can happen on one line from what
can happen on the whole table. The last column concerns $d=64$,
$q=1$ and at least three fractional bits.
\begin{center}
\begin{tabular}{lll}
\toprule
Where & Question & Conclusion\\
\midrule
\hyperref[lem:binary]{Section 10} & Which signs survive a lift? & Test degrees 0 to 3\\
\hyperref[thm:half]{Section 16} & Can every line lose many directions? & Some line retains 58 or more\\
\hyperref[lem:weight]{Section 18.1} & Who carries those directions? & $m\ge (1-v/64)58$\\
\hyperref[sec:cut]{Section 18.3} & Could 62 channels suffice? & No, for every layout\\
\bottomrule
\end{tabular}
\end{center}
For example, the third step by itself forces $m\ge29$ if $v=32$.
It leaves room for a 61-channel fit. The last step asks which
coordinates would have to carry the missing directions. The two
lines used there share the first bank, even if they put their largest
groups in different positions.

\lead{A different question.}
If we allow many outputs to be inaccurate, a rank count alone says
little about the energy retained. The next sections bound that
energy. Readers interested only in exact recovery can go directly
to \hyperref[sec:recovery]{Section 10}.

\section{Charging the extra rank of a modular lift}\label{sec:lift}
Fix some output cells on a common line of the network, after
permuting the targets back to network order. When $l$ is fixed,
leave inputs in their original order. When $k$ is fixed, transpose
the two input indices. For a subset of $a$ cells and a subset $J$
of second input coordinates, write $T_j,X_j,Y_j\in\R^{d\times a}$
for the target, raw and returned slices with second input $j$.
The unnormalized gain on this portion is
\[
 g=\sum_{j\in J}(\norm{T_j}_F^2-\norm{T_j-Y_j}_F^2),\quad
 R=\Big\|\sum_{j\in J} T_j^\top T_j\Big\|_{\rm op}^{1/2}
  +\Big\|\sum_{j\in J} T_j T_j^\top\Big\|_{\rm op}^{1/2}.
\]
Gains add across disjoint portions. No separate positivity is required.

\begin{theorem}[An integer contraction bound]\label{line}
For $R>0$ and $q>\log(2R)$, every feasible fit satisfies
\begin{equation}\label{contraction}
 \boxed{\displaystyle g\le R^2 W\,\frac{b+q}{q-\log(2R)}.}
\end{equation}
If $R=0$ then $g\le0$. The slices need not be orthogonal.
\end{theorem}

\clearpage
\lead{Why use matrices instead of random signs?}
A signed sum of slices can preserve the energy on average while
creating large singular values. We replace each sign by a permutation
matrix. This keeps the divisibility of every coefficient. Long
products of these permutations reproduce the trace moments needed
to rule out concentration of energy on a small fraction of directions.

\begin{lemma}[Finite trace matching]\label{free}
For any integer $r\ge2$ there are permutation matrices $P_j$ of
a common size $h$ such that $\mathcal T=\sum_j T_j\otimes P_j$
satisfies
\[
 h^{-1}\tr((\mathcal T^\top\mathcal T)^r)\le aR^{2r},
 \qquad h^{-1}\Big\|\sum_j V_j\otimes P_j\Big\|_F^2
        =\sum_j\norm{V_j}_F^2
\]
for every family of equally sized matrices $V_j$.
\end{lemma}
\begin{proof}
As in \cite[Theorem~9]{tg}, choose a finite quotient of the free
group separating each nonempty reduced word of length at most
$2r$ from the identity. This follows by residual finiteness and a
finite product. Take the left regular permutations of the generators.
Their normalized trace on every word of length at most
$2r$ in $P_j,P_j^\top$ equals the indicator of reduction to the
empty word. In particular $h^{-1}\tr(P_i^\top P_j)=\mathbf1_{i=j}$,
which gives the second identity by expansion.

We need the two square sums separately for rectangular slices.
Let $L_j$ be the free left shifts, let $L=\sum_j T_j\otimes L_j$
and write $\delta_1$ for the empty word. In the first trace every
term has $2r$ shift factors. Replacing their normalized traces by
the corresponding empty-word coefficients gives exactly
\[
 h^{-1}\tr((\mathcal T^\top\mathcal T)^r)
 =\sum_{i=1}^a\langle e_i\otimes\delta_1,(L^*L)^r
                  (e_i\otimes\delta_1)\rangle
 \le a\norm L_{\rm op}^{2r}.
\]
For completeness let $Q_j$ project onto words beginning with
$s_j^{-1}$. The shifts $L_j(I-Q_j)$ have mutually orthogonal
ranges. Squaring the norm of their sum with coefficients $T_j$
bounds it by $\norm{\sum_j T_j^\top T_j}_{\rm op}$ times the
squared input norm. For the other terms the map into the direct
sum with components $I\otimes L_jQ_j$ is contractive since the
$Q_j$ have orthogonal domains of support. Composing with the block
row $[T_j\otimes I]_j$ costs at most
$\norm{\sum_j T_jT_j^\top}_{\rm op}^{1/2}$. Thus $\norm L_{\rm op}\le R$,
the length-one free Khintchine estimate \cite{free}.
\end{proof}
The finite matrices need not satisfy this operator norm bound.
They have a common constant vector. Only their normalized trace
moments enter the argument.
\clearpage
\begin{proof}[Proof of Theorem~\ref{line}]
Use Lemma~\ref{free} and denote the analogous contractions by
$\mathcal X,\mathcal Y$. With $l$ fixed, each first-bank term factors as
\[
 \left(\sum_j A^\nu_{:j}\otimes P_j\right)
 ((B^\nu_{:l})^\top\otimes I_h),
\]
where the output vector is restricted to the chosen cells. A second-bank
term factors as $(C^\nu_{:l}\otimes I_h)\sum_j D^\nu_{j:}\otimes P_j$
with the same restriction. Each inner dimension is $h$. The transposed
case interchanges the two linear factors of the second bank.
Hence $\rank\mathcal X\le Wh$, $2^b\mathcal X$ is integral and
$\mathcal Y-\mathcal X$ is divisible by $2^q$.

Suppose $g>0$. Put $s=\rank\mathcal Y>0$ and let $P$ project onto
its column space. With $A=\norm{P\mathcal T}_F^2$, the energy identity
and orthogonal projection give
\[
 hg=A-\norm{P\mathcal T-\mathcal Y}_F^2\le A,\qquad
 \norm{\mathcal Y}_F^2\le4A .
\]
The sum of the largest $s$ squared singular values and H\"older's
inequality yield
\begin{equation}\label{moment}
 A\le s^{1-1/r}(ha)^{1/r} R^2 .
\end{equation}

Choose any nonsingular $s$ by $s$ minor of $\mathcal Y$.
In its determinant expansion by columns at most $Wh$ columns
can come from $\mathcal X$ in a nonzero term. Scaling those columns
by $2^b$ makes them integral. All others carry $2^q$. The determinant
is a nonzero integer multiple of $2^{qs-(b+q)Wh}$, even when the
exponent is negative. This elementary product-formula argument
compares divisibility at two with absolute size over the reals.
Applying arithmetic-geometric mean to the squared singular values
of the minor gives
\[
 2^{2(q-(b+q)Wh/s)}
 \le \norm{\mathcal Y}_F^2/s
 \le 4R^2(ha/s)^{1/r}.
\]

Keep the fit and its positive gain fixed and send $r$ to infinity.
Pass to a subsequence with $s/h\to z\in[0,a]$. By \eqref{moment},
$g\le R^2 z$, so $z>0$. The last display now gives
$z(q-\log(2R))\le (b+q)W$. Combining the two inequalities proves
\eqref{contraction}. For nonpositive gain there is nothing to prove.
\end{proof}
\clearpage
\section{Small registers and arbitrary relabeling}\label{sec:split}
\begin{cor}[Diffuse columns]\label{diffuse}
Suppose each reshaped column $M$ of an orthogonal $U$ satisfies
$\norm M_{\rm op}^2\le C_0/d$. Put $R_0=1+\sqrt{C_0}$. Then for
$q>\log(2R_0)$,
\[
 G_U(K,W;b,q)\le\min\left\{H_K,\,
 R_0^2\frac{b+q}{q-\log(2R_0)}\frac Wd\right\}.
\]
\end{cor}
\begin{proof}
Use all $d$ columns on each fixed-$l$ line. Orthogonality gives
$\sum T_j^\top T_j=I_d$, and $\sum T_jT_j^\top=\sum M M^\top
\preceq C_0 I_d$. Apply Theorem~\ref{line} to each of $d$ lines
and divide by $d^2$.
\end{proof}
For the rational family of \cite[Theorem~9.1]{routing}
(see Corollary~\ref{cor:both}), this yields
$O(W/d)$ gain whenever $b/q$ stays bounded and $q$ exceeds the
fixed threshold. For smaller $q$ in this regime, $b$ is bounded
and all entries are eventually below half a grid step. The Walsh
family needs a stronger result because $q$ may equal one while
$b$ grows.

\begin{lemma}[Portions with small row and column sums]\label{portion}
For the Walsh target under any permutation, put
$L=\lfloor d^{1/4}\rfloor$. For sufficiently large $d$ one can
partition all entries into at most $2dL$ portions as in
Theorem~\ref{line}, each with $R\le 2\sqrt{2/L}$.
\end{lemma}
\begin{proof}
Each shift occurs in $d$ cells. Assign its cells to incident rows
or columns with capacity $D/2$ per line for this shift. Indeed,
any subset touching $u'$ rows and $v'$ columns has size at most
$\min(d,u'v')\le D\sqrt{u'v'}\le D(u'+v')/2$. Hall's theorem
with copied vertices applies. Repeat separately for every shift.
There are at most $2d$ nonempty lines of assigned cells.

On one such line with $a$ cells, transpose when required. For fixed
$j$, each column of $T_j$ is a signed coordinate vector divided by
$D$. Distinct shifts select distinct coordinates, also after
transposition. Thus $\norm{T_j}_{\rm op}^2\le (D/2)/D^2=1/(2D)$.
Over all $j$, the two sums of squares are $I_a$ and $(a/d)I_d$.
\clearpage
Color each $j$ independently uniformly with $L$ colors. For a
fixed color the sum of the selected positive matrices
$\operatorname{diag}(T_j^\top T_j,T_jT_j^\top)$ has mean bounded
by $I/L$, with summands bounded by $I/(2D)$. The matrix Chernoff
bound \cite{tropp} gives failure probability at most
$2d(e/4)^{2D/L}$ for exceeding $2I/L$ in the largest eigenvalue.
The union bound over $L$ colors tends to zero. Choose a successful
coloring separately for each line. Each color gives the required
bound on $R$.
\end{proof}

\begin{proof}[Modular converse in Theorem~\ref{joint}]
Apply Theorem~\ref{line} on the portions of Lemma~\ref{portion}.
Since $\log(2R)\le 5/2-\tfrac12\log L$ on nonzero portions,
\begin{equation}\label{small}
 G_U(K,W;b,q)\le
 16\,\frac{b+q}{q+\tfrac12\log L-5/2}\frac Wd
\end{equation}
for all sufficiently large $d$. The denominator is then bounded
below by a positive constant times $q+\log d$. This is uniform
over all splits of $B$. The finitely many smaller dimensions can
be covered by increasing the constant in \eqref{gain}, using
$G_U\le1$ for $W\ge1$. This completes the proof.
\end{proof}

\lead{A finite certificate.}
One need not take $d$ to infinity to apply this test. Any integer
$L\ge1$ with $2dL(e/4)^{2D/L}<1$ and positive denominator in
\eqref{small} works. The diffuse-column bound often gives a better
constant when $q$ is large. Neither bound requires constructing
the finite groups at inference time.

\lead{Why use higher moments?}
At $K=2d$, $b=n$, $q=1$, $W=\lfloor\sqrt d\rfloor$,
the new gain is $\Theta(d^{-1/2})$. The fourth-moment estimate
in Theorem~\ref{thm:lineargrid}, gives only $O(d^{-1/8})$ after including
its additive term. For $q=n$ that estimate gives $O(d^{-1/4})$.
The fixed-gain threshold remains linear. The refinement determines
the scale of a vanishing improvement.

\clearpage
\section{An exact result at the first useful precision}\label{sec:one}
An arbitrary lift can increase matrix rank. At the coarsest useful
precision, however, improving on zero requires hitting a target
coefficient exactly. Parity then places a strong restriction on
which entries can improve together.

\begin{prop}[One channel, arbitrary lifts]\label{single}
For the Walsh family, any $q\ge1$ and all $K$,
\[
 G_U(K,1;n,q)=G_U^*(K,1,n+1)=\min\{H_K,1/d\}.
\]
\end{prop}
\begin{proof}
One channel attains the claimed value by taking a rectangle inside
one block when $K\le2D$ and one full block otherwise.
For the converse multiply the target, raw and returned coefficients
by $D$. The target entries are now $0,\pm1$, the raw entries are
integers, and lifting adds multiples of the even integer $D2^q$.
Work in network order. For a nonzero target entry a positive
reduction of squared error requires equality, hence an odd returned
entry, and the reduction is then one. At a zero target entry every
odd return loses at least one. It suffices to bound total improvement
in these units by $d^2$, since the scaled target energy is $d^3$.

A first-bank raw matrix has rank at most one in the input versus
output flattening. All its nonzero columns modulo two coincide,
since all two-row minors vanish. Let $S$ be their common odd
support, ignoring all-even columns which cannot improve. A column
with shift support $A$ can improve by at most
$|S\cap A|-|S\setminus A|$. Only one of the disjoint shifts can
contain strictly more than half of $S$. It has $d$ columns and
each can improve by at most $d$.

For a second-bank channel, fix $l$ and flatten with rows $i$ and
columns $(j,k)$. Again all nonzero columns modulo two have identical
support. For each $(j,k)$ the scaled target has exactly one nonzero
entry over $i$, because every reshaped output is a signed permutation.
Thus positive gain is possible only for a common singleton support.
For a fixed $k$ at most one $j$ hits this singleton. There is at
most one unit of improvement per output, hence at most $d^2$ in
total. All statements survive arbitrary reassignment of the outputs.
Finally apply Proposition~\ref{obs} and the zero-gain result for
$b<n$ to optimize the register split.
\end{proof}

\lead{Why the bit threshold matters here.}
At $b>n$ the target scaled by $2^b$ becomes even. Matching its
parity then gives no information on which positions can improve.
The preceding proof does not justify the same exact formula at
finer resolutions. The line estimate remains available there.

\clearpage
\section{Fixed labels and arithmetic tensor prices}\label{sec:atg}
The crossing task $I_{ij,kl}=\mathbf1_{i=k}\mathbf1_{j=l}$ becomes
the easy benchmark $S$ under a swap of the outputs. Throughout
this section set $\Pi=I_N$ and $d=2^{\ell}$. Write $E_\times$ and
$G_\times$ for the fixed-label error and gain at specified $b,q$.

\lead{External input.}
We apply Feng \cite[(14.5), Lemma 14.3b]{feng} and its modular
comparison \cite{atg}. A wire costs length times log alphabet size.
A price $P$ is the supremum over the compatible functionals in
\cite[Section~3]{feng}. Take $m,v\le d^\gamma$, $0\le\gamma<\sqrt2$. Use the square
with corners $(\pm1/\sqrt2,\pm1/\sqrt2)$, semiperimeter
$\Delta=2\sqrt2$, and set
\[
 g_\gamma=4\big[1-\cos(\arccos(\gamma/2)-\pi/4)\big],
 \qquad \lambda=g_\gamma\ell/\Delta-1.
\]
The two diagonal wires cost $4\ell$. In the first bank, moving the
two internal sites a distance $x$ from the center in opposite
horizontal directions costs at most
$4\ell\sqrt{(1/\sqrt2-x)^2+1/2}+2x\gamma\ell$.
Minimizing for $0\le x\le1/\sqrt2$ gives $(4-g_\gamma)\ell$.
The second bank uses vertical movement. Adding them costs at most
another $\Delta$, so the target minus raw price is at least
$\Delta\lambda$. The center gathers the target with zero excess.
A missing bank can always be padded by a zero channel.

For a fit of relative norm error $\eps<1$ and every integer $k\ge1$,
set $t=(1+kb/q)^{-1}$ and $\alpha=\log(1+3\eps^k)$. The cited
comparison gives, whenever $\alpha<t$,
\begin{equation}\label{feng}
 (t-\alpha)(\lambda-\log k)
 \le h(t-\alpha,\alpha,1-t),\qquad h(p)=-\sum_i p_i\log p_i .
\end{equation}
Use $0\log0=0$. Indeed set $V=I-2^q Z$ and $L'=V-X$.
The lift $I^{\otimes k}-V^{\otimes k}$ is divisible by $2^q$ and
the residual $(L')^{\otimes k}$ has relative norm $\eps^k$. On the
$2^{-kb}$ grid the remaining tensor is
\[
 V^{\otimes k}-(L')^{\otimes k}
 =\sum_{j=0}^{k-1}V^{\otimes j}\otimes X\otimes(L')^{\otimes(k-1-j)}.
\]
Gathering bounds the price of each nonzero $V,L'$ by $4\ell$.
Product additivity for each functional bounds each nonzero term
by $(k-1)4\ell+P(X)$. Summation costs at most $\Delta\log k$.
Thus the gap from $4k\ell$ is at least $\Delta(\lambda-\log k)$.
Divide \cite[(14.7)]{feng} by $\Delta$ to get \eqref{feng}.
Keeping the $t$ dependence of entropy gives a finite-size rate.
\clearpage
\begin{theorem}[A quantitative crossing bound]\label{cross}
Let $W\le d^\gamma$ and assume $\lambda>0$. Any positive integer
$k$ satisfying
\begin{equation}\label{condition}
 4e\, k(1+kb/q)\le 2^\lambda
\end{equation}
gives the following bound, where $e$ is Euler's number:
\[
 G_\times(K,W;b,q)\le
 \min\left\{ H_K,\,
 1-\left(\frac{\ln 2}{3\lambda(1+kb/q)}\right)^{2/k}\right\}.
\]
If $b/q=O(d^\beta)$ with $0\le\beta<\xi:=g_\gamma/\Delta$, then
$G_\times=O((\log d)d^{-(\xi-\beta)/2})$. For $b=0$ the rate
improves to $O((\log\log d)d^{-\xi})$.
\end{theorem}
\begin{proof}
Put $A=\lambda-\log k$. Condition~\eqref{condition} says
$A\ge1+\log(2e/t)$. If $\alpha<t$, splitting the three-part entropy
into a binary decision and a conditional binary choice gives
\[
 h(t-\alpha,\alpha,1-t)
 \le -t\log t-(1-t)\log(1-t)+t
 \le t\log(2e/t).
\]
By \eqref{feng}, $\alpha\ge t/A\ge t/\lambda$. This also holds if
$\alpha\ge t$. Hence $\eps^k=(2^\alpha-1)/3\ge t\ln 2/(3\lambda)$.
Squaring after taking the root converts norm error to our loss.
Zero fits and fits with $\eps\ge1$ satisfy the bound directly.

For the first rate take $k$ of order $d^{(\xi-\beta)/2}$ with a
sufficiently small prefactor, using $2^\lambda=d^\xi/2$.
For $b=0$ take $k$ of order $d^\xi$. Apply $1-e^{-u}\le u$ to
the error bound. In the latter case only $\ln(3\lambda/\ln 2)$
remains in the numerator.
\end{proof}

\begin{cor}[Total precision and the width transition]\label{phase}
For fixed labels, $W\le d^\gamma$ and $B=O(d^\beta)$ with
$\beta<\xi$, the first rate above holds for $G_\times^*$ uniformly
in $K$. For every $\eta>0$, $W\ge d^{\sqrt2+\eta}$ and sufficiently
large $d$, $E_\times^*=1-H_K$ for every $K$ and $B\ge1$.
\end{cor}
\begin{proof}
Use Theorem~\ref{cross} with $b/q\le B$ and a common $k$.
The integral crossing construction \cite[Theorem 4.1]{euclid}
as specialized in \cite[Theorem 14.3]{feng} has total width
$d^{\sqrt2+o(1)}$. Mask the two input indices to a balanced
rectangle. These masks absorb into \eqref{routes}, leave the
returned table integral and attain Proposition~\ref{obs}.
\end{proof}
\clearpage
\begin{prop}[What a smaller observation window buys]\label{window}
Fix two coordinate sets of size $h\le d$, one in each input.
Require the returned predictor to depend only on these coordinates.
For the crossing target the optimal gain is exactly
\[
 \frac{h^2}{d^2}G_{\times,h}(2h,W;b,q),
\]
where the second subscript denotes ambient size. The same identity
holds after optimizing the split of $B$.
\end{prop}
\begin{proof}
Every coefficient outside the measured input rectangle must vanish.
Its omitted target energy is $d^2-h^2$. Restricting the two input
indices and the corresponding output indices preserves both bank
widths, the grid and the modulus. The remaining error is at least
the optimal error on the smaller square, multiplied by $h^2$ before
normalization. Conversely zero-extend each factor and lift from
that square. No other output contributes error on the observed
input pairs. The identity holds for each split.
\end{proof}
For arbitrary learned readings the displayed gain is achievable at
$K=2h$. It need not give a converse. For example, the rate in
Theorem~\ref{cross} is absolute and can be weaker than the observation
ceiling for small $K$. A bound relative to $H_K$ in this setting
would require additional control on the measured subspace.

\section{Stability and interpretation}
\begin{prop}[Perturbation of the task and implementation]\label{stable}
Keep the feasible set fixed and normalize by $d^2$ even for a
nonorthogonal target. For any target perturbation $D'$,
\[
 \left|\sqrt{E^*_{U+D'}}-\sqrt{E^*_{U}}\right|
 \le \norm{D'}_F/d .
\]
If the actual coefficients of a chosen fit differ from the certified
ones by $H$, its root error changes by at most $\norm H_F/d$.
\end{prop}
\begin{proof}
Apply the triangle inequality to each fit, take the infimum and
interchange targets. The same argument without the infimum proves
the second assertion.
\end{proof}

\lead{Where stability stops.}
Rounding $s$ entries to the nearest grid point costs at most
$\sqrt{s}\,2^{-b-1}/d$ in root error if all others stay unchanged.
This estimates the implemented table. Rounding can increase rank
or violate the raw factorization. Under principal decoding into
$[-2^{q-1},2^{q-1})$, a perturbation smaller than the distance
to every wrap boundary preserves the lift indices. At the boundary,
two adjacent grid points can decode a distance $2^q-2^{-b}$ apart.
Thus stability in returned coefficients does not imply stability
in pre-decoding arithmetic.
\clearpage
\clearpage
\section{Which directions survive a modular lift?}\label{sec:recovery}
The first useful grid for a Walsh task has $b=n$. For exact recovery,
adding fractional bits beyond this point has no effect at fixed $q$.
Indeed the scaled raw table in network order must satisfy
\begin{equation}\label{eq:res}
 DX\equiv DU\Pi^{-1}\pmod {2^p},\qquad p=n+q .
\end{equation}
In particular $DX$ is integral, even when $2^b$ is much larger than
$D$. We will use the same congruence on every column returned exactly
by an approximate fit.

\lead{A local arithmetic spectrum.}
For an integer matrix $A$ let $\nu_i$ be the two-adic valuations of
its nonzero Smith factors. Write
\[
 L_A(z)=\sum_i z^{\nu_i},\qquad r_p(A)=\sum_{j<p}[z^j]L_A(z).
\]
The two-point direct-sum formula of OpenAI
\cite[Theorem 3.5 and Example 3.6]{elliptic} motivates this choice.
At sites a distance $s>0$ apart, the local value of a nonzero Smith
diagonal at scale $t>0$ is $s\log L_A(2^{-1/(st)})$, with logs
converted to base two. The distance weights the shared index and
the valuation weights its coefficient. Here we need a cutoff of the
whole polynomial rather than its value at a single scale. We use
only integer operations in this section. There is no assumption
that task loss is a valuation.

\begin{theorem}[A uniform exact-width bound]\label{thm:exact}
Let $d=4^n$, $b\ge n$, $q\ge1$ and put
\[
 c_p=\sum_{j=p}^{2n}\binom{2n}{j},\qquad w_p=d-\lfloor c_p/2\rfloor .
\]
For every output permutation and arbitrary lifts, exact recovery
requires $K=2d$ and $W\ge w_p>3d/4$. For $q\ge n$ the minimum
over layouts at full observation is $d$. At any $q$, a prescribed
layout requires $W\ge d$ if some line contains each shift fewer
than $2^p$ times. Equality can fail (see \hyperref[fixed:layouts]{the fixed-layout supplement}).
\end{theorem}

With a freely chosen split of $B\ge n+1$, the bound with $p=n+1$
always applies. The conclusion for $q\ge n$ does not follow merely
from $B\ge2n$, since the optimizer can choose $q=1$.

\lead{Plan.}
First count the surviving directions in each group of equal shifts.
Then certify all groups on a line simultaneously by a matrix
substitution. Finally charge the missing directions over rows and
columns together. Counting the two orientations separately loses
a factor of two in the deficit.
\clearpage
\subsection{Local ranks and a binary test}
Set $G=\mathbb F_2^{2n}$. For $A\subseteq G$ let
$H_A=((-1)^{x\cdot a})_{x\in G,a\in A}$ and let $h_p(A)$ be the
binary rank of the evaluations on $A$ of the squarefree monomials
of degree strictly below $p$, including the constant. In a group
of outputs with a given shift, $A$ indexes its characters. Up to
signs and coordinate permutations, $H_A$ records the nonzero
entries of those scaled outputs. This holds also after transposing
the inputs, since a translation changes a character only by a sign.

\begin{lemma}[Binary evaluation rank and support]\label{lem:binary}
One has $r_p(H_A)\ge h_p(A)$. Every nonzero binary dependence
among the evaluation columns has support at least $2^p$. For the
full set $L_{H_G}(z)=(1+z)^{2n}$ and $h_p(G)=d-c_p$.
\end{lemma}
\begin{proof}
For a coordinate subset $S$, inclusion-exclusion gives
\[
 \sum_{R\subseteq S}(-1)^{|R|}H_A(\mathbf1_R,:)
 =2^{|S|}\Big(\prod_{i\in S}a_i\Big)_{a\in A}.
\]
Divide by this power for
$|S|<p$ and reduce modulo two. In Smith coordinates all these
integral rows vanish in positions with valuation at least $p$
or zero Smith factor. The coordinate transformations are invertible
modulo two. This proves the inequality.

The weight assertion is the dual Reed--Muller distance \cite{rm}.
Take a nonzero dependence. For $p=1$
its weight is even. For $p>1$ a coordinate separates two points
of its support. Multiplying each test of degree below $p-1$ by
the indicator of either value of this coordinate shows that both
nonempty parts are dependences at level $p-1$. Induction proves
the claim. On the cube all squarefree monomials are independent
by triangular evaluation on subsets. The full character matrix is
a tensor power of the order-two matrix with Smith diagonal $(1,2)$,
which gives the polynomial.
\end{proof}

\lead{Why the location of a direction matters.}
For a shift group with $r=r_p(H_A)$, take an integral Smith basis
of its image and divide each of the first $r$ transformed columns
by the corresponding power of two. Their reductions span an
$r$-dimensional binary space $V_A$ of functions of $x$. Equivalently
this space consists of the reductions of $2^{-(p-1)}H_A u$ for
integral $u$ giving integral results, as is seen in Smith coordinates.
Translation of $x$ only changes column signs, so $V_A$ is translation
invariant. This symmetry will let distinct shifts use disjoint
coordinates.
\clearpage
\subsection{A simultaneous certificate on one line}
\begin{lemma}[Line bound]\label{lem:lineexact}
Take any set of exactly returned cells on one network line.
Let $A_\tau$ be the characters present at shift $\tau$ in this set.
Then
\[
 W\ge\sum_{\tau}r_p(H_{A_\tau})\ge\sum_{\tau}h_p(A_\tau).
\]
\end{lemma}
\begin{proof}
Orient the inputs as in Section~\ref{sec:lift}. After identifying
the input coordinates with $G$ in the appropriate order, shift
$\tau$ has support $j=i+\tau$. For each shift make the column
operations and divisions just described on the scaled raw columns.
By \eqref{eq:res} the normalized columns are integral and reduce
to the indicated functions on their own shift and zero elsewhere.
Every division costs at most $p-1$ powers of two.

For each $\tau$, put $r_\tau=\dim V_{A_\tau}$. We need disjoint
sets of $r_\tau$ input coordinates where the corresponding basis
functions evaluate invertibly. For any $S\subseteq G$ the evaluation
rank on $S$ is at least $r_\tau |S|/d$. Indeed, translate a fixed
basis of evaluation points uniformly and count its expected
intersection with $S$. Put $r=\sum_\tau r_\tau\le d$. By the
matroid union theorem \cite{union} the maximum size of a disjoint
union of independent evaluation sets is at least
\[
 \min_{S\subseteq G}\{d-|S|+r|S|/d\}=r .
\]
Thus all groups can take bases at once.

Substitute $d$ by $d$ matrices $P_j$ with
$P_j e_x=z_{j,x} e_{x+j}$, using independent indeterminates.
As in Theorem~\ref{line} the contracted raw matrix has rank at
most $Wd$ over the rational function field, unchanged as an upper
bound by our column operations. Reduce the normalized columns
modulo two. A column from shift $\tau$ with auxiliary index $x$
lands in rows $(i,x+i+\tau)$. The matrix therefore splits into
$d$ blocks labeled by $u=x+\tau$, with entries
\[
 f_{\tau,a}(i)\,z_{i+\tau,u+\tau},
 \qquad f_{\tau,a}\text{ a basis function of }V_{A_\tau}.
\]
In each block the variables are distinct for distinct $(i,\tau)$.
On the union of the disjoint bases, the monomial assigning those
rows to their chosen groups has coefficient the product of the
basis determinants. It is nonzero. Thus every block has rank $r$.
A nonzero minor modulo two remains nonzero in characteristic zero,
so $rd\le Wd$.
\end{proof}
\clearpage
\subsection{Charging both orientations}
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
In a full line let its binary deficit be the sum of
$|A_\tau|-h_p(A_\tau)$ over shifts. For one shift, embed all its
row dependences by zero extension into the dependence space for
$G$. Their sum is direct by disjointness, and likewise for columns.
The two sums intersect trivially. Indeed, a nonzero vector in the
intersection occupies at least $2^p$ cells of a nonempty row by
Lemma~\ref{lem:binary}. Each such column contains at least $2^p$
occupied cells. This requires $2^{2p}>d$ copies of that shift,
which has only $d$ copies in all.

Thus the sum of row and column deficits for this shift is at most
$c_p$. Across the $d$ shifts, some one of the $2d$ lines has deficit
at most $\lfloor c_p/2\rfloor$. Apply Lemma~\ref{lem:lineexact}.
Since $p\ge n+1$, binomial symmetry gives $c_p<d/2$.
The specified line has zero deficit by Lemma~\ref{lem:binary}.
Proposition~\ref{obs} forces full observation. For $q\ge n$, $c_p\le1$
and Theorem~\ref{joint} attains $d$ in its own layout.
\end{proof}

\begin{cor}[An error floor at every precision]\label{cor:floor}
For any split with $b\ge n$ and any permutation,
\[
 E_U(K,W;b,q)\ge
 \max\left\{1-H_K,\ \frac{2^{-2b}}d
                 (d-W-c_p/2)_+\right\}.
\]
\end{cor}
\begin{proof}
Discard a cell if its returned coefficient column is inexact.
Each discard reduces the binary rank on its row and its column by
at most one each. Summing Lemma~\ref{lem:lineexact} over all lines
forces at least $d(d-W-c_p/2)_+$ discarded cells. Each costs at
least $2^{-2b}$ squared error before normalization.
\end{proof}

\lead{A simultaneous obstruction to line tests.}
For $q<n$ there is a single lifted raw array with a real column
dependence on \emph{every} row and column. Number lines and shifts
cyclically from $0$ to $d-1$. In cell $(i,j)$ put shift $i$ if
$j-i\bmod d<d/2$, and shift $j$ otherwise. Each shift occurs in
two disjoint half-lines. Index a character by the binary
digits of $j-i\bmod d$. This uses two complementary affine
hyperplanes per shift and every label once. Remove the constant
sign of each character temporarily so it is evaluated on the first
input. In each half the sum of the scaled columns is divisible
by $d/2$ by character orthogonality, hence by $2^p$. Subtract the
sum from the first column in increasing character order and restore
the signs. These disjoint changes give a dependence on every line.
They give no common factorization of width $d-1$.
\clearpage
\section{Residual error when wrapping is allowed}\label{sec:near}
Exact recovery and near recovery require different arguments.
Here the rank is measured on the returned line, which can have
arbitrary real errors on the grid. We let the register pay for
any increase in this rank over the raw width.

\begin{theorem}[An additive width allowance]\label{thm:near}
For $b\ge n$, set
\[
 a=\left\lfloor\frac{d(b+\log(2d))}{b+q}\right\rfloor,\qquad
 L=1-H_K,\qquad t=(d-W)_+ .
\]
For the Walsh task with arbitrary relabeling and lifts,
\[
 \boxed{\quad\max\{L,(t-a)_+/d\}
 \le E_U(K,W;b,q)\le \min\{1,L+t/d\}.\quad}
\]
In particular if $b+q>d(b+\log(2d))$, the error lies within a
factor two of the lower bound, and at $K=2d$ equals $t/d$.
More generally if $t\ge2a$ the factor is at most three.
For arbitrary bit splits, including optimization over $B\ge n+1$,
the factor is at most two whenever $L\ge t/d$.
\end{theorem}

\begin{proof}
The upper bound is the construction of Theorem~\ref{joint}.
Take any fit of normalized error $E\le1$ and a fixed-$l$ line
of squared error $e_0\le dE$. Work in network order.
Write $Y_j$ for the returned slices on this line. We use the
standard noncommutative rank identities
\cite{iqs,blowup} over the complex numbers, with $h=d$:
\[
 r=\min_{S\le\mathbb C^d}
 \left(d-\dim S+\dim\sum_jY_j S\right)
 =h^{-1}\rank\left(\sum_jY_j\otimes Z_j\right),
\]
where the entries of $Z_j$ are independent commuting variables
and rank is over their function field. The first formula is the
shrunk-subspace characterization. The second uses stabilization
at size at least $d-1$ \cite[Corollary 3.2]{blowup}.

Take a minimizing $S$ and let $P$ project onto $\sum_jY_j S$.
For the target slices, $\sum_jT_j^*T_j=\sum_j T_jT_j^*=I$ by
orthogonality and the scaled permutation property. Writing $Q$
for projection onto $S$, we obtain
\[
 e_0\ge\sum_j\norm{(I-P)T_j Q}_F^2
 \ge \dim S-\tr P=d-r.
\]
Thus near recovery forces high returned rank, regardless of the
way the output columns were permuted.
\clearpage
It remains to bound $r-W$. Suppose $r>W$ and choose a nonzero
minor of size $rh$ of $\sum_j2^bY_j\otimes Z_j$. Its polynomial
has integer coefficients. Every coefficient is divisible by
$2^{(b+q)(r-W)h}$. Indeed, expand by columns using the raw and
lifted parts. More than $Wh$ raw columns give a zero determinant
by the route factorization of Theorem~\ref{line}. All other
columns from the correction carry a factor $2^{b+q}$. This uses
integrality of the entire scaled raw table, with no integrality
assumption on its separate factors.

Let each variable range over the complex unit circle. Every
coefficient is bounded by the maximum absolute value there by
Fourier inversion. At every such point Cauchy--Schwarz and the
line error give
\[
 \Big\|\sum_jY_j\otimes Z_j\Big\|_F^2
 \le d h^2\sum_j\norm{Y_j}_F^2
 \le d h^2(\sqrt d+\sqrt{e_0})^2\le4d^2 h^2 .
\]
Applying arithmetic-geometric mean to the minor and taking logs
gives
\[
 (b+q)(r-W)\le r\big(b+\log(2d\sqrt{h/r})\big)
                 \le d(b+\log(2d)).
\]
The last expression before the inequality increases with $r$
on $[1,d]$ for $h=d$. Since $r-W$ is integral, it is at most $a$.
Combining with $dE\ge d-r$ and Proposition~\ref{obs} proves the
bounds. The factor claims follow by comparing the maximum and
the sum. When $L\ge t/d$ only the observation bound and the
construction are needed, so optimizing the split preserves the claim.
\end{proof}

\lead{A second exact error regime.}
Suppose only the second bank is allowed, with $b=n$ and any $q$.
Then every scaled raw output has rank at most $W$. Modulo two
its discrepancy from the target has rank at least $t$, since each
scaled target is a permutation modulo two. Therefore at least $t$
entries per output are wrong by at least $1/D$. This proves
$E\ge t/d$, with equality at full observation by the same construction.
This argument does not allow a first-bank correction.

\lead{What remains.}
The large-register theorem controls the residual error itself.
It is a sufficient range, not a proposed sharp register threshold.
When the split is optimized, a large total budget can also fund
very fine fractions with a small modulus. For that case neither
the exact-width conclusion at $q\ge n$ nor the additive allowance
alone settles the width-dominated near-zero regime.

\clearpage
\clearpage
\section{One set of matrices for all lines}\label{sec:shared}
A rank test on each separate line can miss a constraint. The
matrices $A^\nu$ in the first bank of \eqref{routes} must work on
all lines at once. We exploit this constraint even if the network
factors are arbitrary real numbers. The key will be to recover a
common rational subspace before reducing any new object modulo two.

\begin{theorem}[One fewer integer bit]\label{thm:jointlines}
Let $d=4^n$, $b\ge n$ and $q\ge\max\{1,n-1\}$. With arbitrary
output permutations and arbitrary modular lifts the exact width
at $K=2d$ is $d$. More quantitatively, if $t=d-W>0$, at least
$dt/2$ outputs must have an incorrect coefficient. Consequently
\[
 E_U(K,W;b,q)\ \ge\
 \max\{1-H_K,\,2^{-2b}t/(2d)\}.
\]
This covers every admissible split for $d=4,16$. For $d\ge64$
it leaves a range of smaller moduli.
\end{theorem}

\lead{Why a common matrix helps.}
Use only the cells returned exactly. On line $\ell$ let $e_\ell$
count discarded cells and let $A_{\ell,\tau}$ be the set of
remaining characters of shift $\tau$. Define
\[
 R_\ell=\sum_\tau h_p(A_{\ell,\tau}),\qquad
 \delta_\ell=d-e_\ell-R_\ell,\qquad p=n+q.
\]
By Lemma~\ref{lem:lineexact}, $R_\ell\le W$. Call the line
saturated if $R_\ell=W$. We prove that for $W<d$ at most half
of the $2d$ lines can be saturated, provided the fit has at least
one exact cell. This statement holds at \emph{every} precision.

On a saturated line the sum of the Smith cutoff ranks is exactly
$W$ as well. Apply the normalizations of Lemma~\ref{lem:lineexact}
to $DX$ on the retained cells. Write $B_1,\ldots,B_W$ for the
resulting integral matrices. Their reductions are independent,
and their binary span is the direct sum of the spaces $V_{A_{\ell,\tau}}$
on their respective shifts. Use the original input order when
comparing different lines. A transpose for a column test is
undone after that test.

\lead{Two levels of precision.}
The first reduction detects a common shift. The next bit
distinguishes two different characters on that shift. Even a
shift present on every line cannot bypass the second check.
\clearpage
\begin{lemma}[Recovering the common span]\label{lem:common}
On every saturated line with $W<d$, every first-bank matrix
belongs to $\operatorname{span}_{\R}\{B_1,\ldots,B_W\}$.
\end{lemma}
\begin{proof}
In the orientation of Lemma~\ref{lem:lineexact} write
$\mathcal C(F)=\sum_j F_{:j}\otimes P_j$, a matrix of size $d^2$
by $d$, using that lemma's weighted translations. The concatenation
of the $\mathcal C(B_i)$ has rank $Wd$. Its columns lie in a space
generated by the $m$ contracted first-bank matrices and the $v$
blocks $C^\nu_{:l}\otimes I_d$ for fixed $l$, or the corresponding
blocks after transposition. That space has dimension at most $Wd$.
Hence every contracted first-bank column belongs to the concatenated
image over the field of real rational functions.

For an unknown $F$ this membership is a system of rational linear
equations in its entries. Indeed, append one column of $\mathcal C(F)$
at a time and equate all coefficients of the enlarged minors of
order $Wd+1$ to zero. If the real solution space strictly contains
the span in the claim, it also has a rational solution outside the
rational span. We could then choose an integral solution $F$ whose
reduction is independent of the $B_i$ modulo two. To see this,
the intersection of a rational subspace with the integer lattice
is saturated and has a basis extendible to an integral basis by
Smith reduction. Its reduction therefore has its full dimension.

Choose a shift where the component of this reduction is outside
the corresponding function space. In the block decomposition
indexed by $u$ of Lemma~\ref{lem:lineexact}, fix an auxiliary
input $x$. Projecting this appended column to $u=x+\tau$ isolates
exactly the chosen shift $\tau$. In that block we now have $W+1$
independent functions within their respective groups, with the
new function added to one group. We check the disjoint-basis
condition even though the enlarged group need not be invariant.

For a proper subset $S$ of the $d$ coordinates the old sum of
evaluation ranks is at least $\lceil W|S|/d\rceil$. This is at
least $W+1-d+|S|$, since $W<d$ and
$W|S|/d>W-d+|S|$. For the whole set the new sum is $W+1$.
Matroid union and the same nonzero monomial as before give
block rank $W+1$. Thus the appended column is outside the old
image modulo two. Together with the old full rank $Wd$ this
contradicts the rational equations. No reduction of a real factor
was used.
\end{proof}
\clearpage
\begin{lemma}[The second bit]\label{lem:second}
If $W<d$ and some cell is exact, at most $d/2$ lines in either
orientation are saturated.
\end{lemma}
\begin{proof}
An exact cell has scaled raw matrix equal modulo two to a permutation
matrix, hence of real rank $d$. The second bank alone has rank at
most $v$ on that cell. Thus some first-bank matrix is nonzero.
If there are saturated lines, their rational spans from
Lemma~\ref{lem:common} have a nonzero common real vector, hence
a nonzero rational vector by rational linear algebra. Choose a
primitive integral common matrix $F$.

On each such line express $F$ in the $B_i$. The coefficients have
odd denominators because the vectorized $B_i$ have a minor of
odd determinant. Work in the ring of rationals with odd denominator,
where reduction modulo four is defined. Suppose there are more
than $d/2$ saturated lines in one orientation. Each shift on which
$F$ is nonzero modulo two must occur on all these lines. It has
only $d$ occurrences, so it is a singleton on at least two of
them. Its component in $F$ is therefore the constant one modulo
two throughout that shift.

Choose one scaled raw column in each nonempty group before
forming the intersection. In the target Smith calculation its
entries on the shift are units. Use one as first pivot and clear
the column by row operations. Subtract multiples of this column
from the others, then diagonalize the remaining block. The
chosen right column is unchanged and its first divisor is one.
Thus the new normalized basis contains that raw column undivided.
The intrinsic description of $V_A$ in the local rank argument
shows that its binary span is unchanged. Lemma~\ref{lem:common} applies
to this choice on every line.

Modulo two, each chosen column is the constant one on its own
shift and zero elsewhere. Their sum over the odd shifts equals
$F$ modulo two. Independence forces every other coefficient
to be even. Off its own shift each normalized column is even,
and each undivided one vanishes modulo four since $p\ge2$.
Thus on a singleton shift the restriction of $F$ modulo four
is exactly an odd multiple of its character, including its
constant sign. Two singleton lines in this orientation are
disjoint. They give distinct characters, which cannot be odd
multiples modulo four: evaluation at zero fixes the scalar and
some other input gives opposite signs. This contradiction proves
the bound.
\end{proof}

\begin{cor}[An extra half unit of deficit]\label{cor:extra}
At every precision, for $1\le W<d$ the number $e$ of inexact cells
satisfies
\[
 e\ge d(d-W+1/2-c_p/2)_+ .
\]
\end{cor}
\begin{proof}
By Lemma~\ref{lem:second}, at most $d$ lines have $e_\ell+\delta_\ell=d-W$. The rest pay
at least one more. Sum over all lines using
$\sum e_\ell=2e$ and $\sum\delta_\ell\le dc_p$ as in
Theorem~\ref{thm:exact}. If no cell is exact, the bound follows
from $W\ge1$.
\end{proof}
\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:jointlines}]
If no cell is exact the result follows immediately. Otherwise
put $a=\max\{2,t\}$. For one shift, in each line count the
binary nullity of its retained character set, truncated at $a$.
We claim that the sum over all rows and columns is at most $a$.

By Lemma~\ref{lem:binary}, positive nullity needs $2^p\ge d/2$ cells
of that shift. At $q\ge n$ even two such lines are impossible
as the minimum support is at least $d$. For $q=n-1$ we have
$d\ge16$. Three such lines would occupy at least $3d/2-2>d$
cells, since at most two opposite-orientation pairs intersect.
If there are two, neither can have nullity two or greater.
Two independent binary dependences and their sum all have weight
at least $d/2$. Each coordinate is counted at most twice, so
their union has size at least $3d/4$. Even allowing a shared
cell, $3d/4+d/2-1>d$. Hence two contributing lines cost exactly
two units together, establishing the claim.

Truncating after summing cannot increase the charge, so
$\sum_\ell\min(a,\delta_\ell)\le da$. For $t\ge2$, every line
satisfies $e_\ell+\min(a,\delta_\ell)\ge t$ by Lemma~\ref{lem:lineexact}.
Thus $2e+dt\ge2dt$. For $t=1$, Lemma~\ref{lem:second} allows at most
$d$ saturated lines to pay
one unit, and all others pay at least two even after truncation.
Consequently $2e+2d\ge3d$. In either case $e\ge dt/2$.
Every discarded cell costs at least $2^{-2b}$ squared error.
At full observation the construction of Theorem~\ref{joint}
attains width $d$.
\end{proof}

\lead{A check on the boundary.}
At $d=16$, $q=1$, the old binomial deficit is $c_3=5$ and
Theorem~\ref{thm:exact} alone gives $W\ge14$. Theorem~\ref{thm:jointlines}
gives 16. In particular the half-line example of
Section~\ref{sec:recovery} cannot be implemented below width
16 by changing its lift. At $W=15$ at least eight returned
columns must be incorrect.

\lead{The obstruction at smaller moduli.}
When $q\le n-2$, a single shift can support several lines of
nullity greater than one. The proof recovering a common matrix
works on saturated lines at any precision. It does not force
enough lines to be saturated in this regime.
\clearpage
\subsection{The next modulus}
\begin{theorem}[Quadratic dependences]\label{thm:quad}
Let $n\ge3$, $q=n-2$, $b\ge n$, $h=2n$ and $t=d-W>0$.
For all permutations and lifts the number of inexact cells satisfies
\[
 e\ \ge\ \tfrac d2(t-h+1)_+ .
\]
In particular the exact width lies in $[d-2n+1,d]$.
At $d=64$ this gives $59\le W_{\rm exact}\le64$, including when
the total budget $B\ge4$ may be split freely.
\end{theorem}
\begin{proof}
Put $M=d/4=2^p$. A binary dependence on a group of characters
extends by zero to a function on the $h$-cube orthogonal to all
monomials of degree below $h-2$. These functions are exactly
the evaluations of multilinear polynomials of degree at most two.
Indeed products of the two classes miss some variable, and the
dimensions add to $2^h$. We need only a few support bounds from
the theory of generalized Reed--Muller weights \cite{hp}. We
give the details to specify the integer margins.

A space of $j$ independent dependences occupies at least
$(2-2^{1-j})M$ positions: sum the weights of its $2^j-1$ nonzero
words and count $2^{j-1}$ hits per occupied position. In particular
$j=h$ needs at least $2M$ positions after rounding up.

For $j=h+1$ we claim at least $2M+2$ positions. Choose distinct
leading monomials by elimination in graded lexicographic order.
Every squarefree multiple of any one of these monomials occurs
as the leading monomial of a function supported on the same union:
multiply the corresponding polynomial by the missing variables
and reduce $x_i^2=x_i$. The leading term has no repetition and
all others remain lower. Thus the number of subsets containing
at least one of the leading sets bounds the support from below.

A constant covers everything. Two singletons cover $3d/4$.
With just one singleton some edge must avoid it, giving coverage
at least $5d/8$. Otherwise there are $h+1$ distinct edges on $h$
vertices. A vertex has degree at least three, and an edge avoids
that vertex. Among subsets containing the vertex, at least $7/8$
meet a neighbor. Among the others, at least $1/4$ contain the
avoiding edge. This gives at least $9d/16\ge2M+2$ positions.
\clearpage
\lead{Combining the support bounds.}
For a single shift, charge each line its binary nullity truncated
at $a=\max\{h+1,t\}$. The total charge for this shift is at most
$a+h-1$. To see this, five contributing lines already need at least
$5M-6>d$ cells since there are at most six crossing pairs.
Four require nullity one on each, since $4M+M/2-4>d$.
With three lines, a nullity of at least three and another of at
least two would need $7M/4+3M/2+M-2>d$. Thus the total is at
most $\max\{6,a+2\}$. Finally in the two-line case, if one nullity
reaches $h+1$, the other is at most $h-1$ since
$(2M+2)+2M-1>d$. Otherwise the sum is at most $2h$.
This proves the charge bound in every case.

Summing over shifts gives
$\sum_\ell\min(a,\delta_\ell)\le d(a+h-1)$.
For $t\ge h+1$, every line pays at least $t$ after including
$e_\ell$, hence $2e\ge d(t-h+1)$. At $t=h$ at most $d$ lines
are saturated by Lemma~\ref{lem:second}, and the remainder pay
at least $h+1$. Thus $2e\ge d(2h+1)-2dh=d$.
If no cell is exact the claim is immediate. For smaller $t$ it
is vacuous. The last assertion uses Theorem~\ref{thm:jointlines}
for the other admissible integer bit counts when $n=3$.
\end{proof}

\lead{Why saturation alone stops here.}
Use the cyclic half-lines of Section~\ref{sec:recovery} at this
modulus. Every line has one affine hyperplane of characters of
one shift and $d/2$ singleton shifts. Quadratic functions supported
on the hyperplane form a space of dimension $h$. After an affine
change of variables such a function is the indicator of the first
coordinate times an affine function of the other $h-1$ coordinates.
Consequently every line has $R_\ell=d-h$. At a hypothetical
width $d-1$, no line saturates the binary test. This is a limitation
of the certificate, not a construction of a narrower network.

\lead{Using the result at nonzero error.}
Each incorrect cell costs at least $2^{-2b}/d^2$ in normalized
error. In particular at $q=n-2$ the error is at least
$2^{-2b}(d-W-2n+1)_+/(2d)$. Small errors spread across many
cells can make this estimate weak. The next section instead
prices the rank of the full returned line.

\clearpage
\section{A smaller allowance for residual error}\label{sec:freeerr}
The proof of Theorem~\ref{thm:near} uses a generic substitution
to witness the rank, then bounds its size on a torus. We can avoid
that size penalty. Integer permutations preserve the line energy
exactly. To ensure that they also witness the required rank we
use a free-field theorem.

\begin{theorem}[A scalar error test]\label{thm:scalar}
Assume $b\ge n$, $0\le W<d$ and write $E=E_U(K,W;b,q)$.
For $W<r\le d$ integral, set
\[
 J_r=\left(\sqrt{r/d}\,2^{\,q-(b+q)W/r}-1\right)_+^2,
 \qquad J_W=0 .
\]
For arbitrary lifts and output permutations,
\begin{equation}\label{eq:scan}
 E\ \ge\ \max\left\{1-H_K,\
   \min_{W\le r\le d}\max\{1-r/d,J_r\}\right\}.
\end{equation}
In particular with
$a'=\lfloor d(b+1)/(b+q)\rfloor$ one may replace the allowance
$a$ of Theorem~\ref{thm:near} by $a'$. The lower bound can also
be combined with the cell counts in Section~\ref{sec:shared}.
\end{theorem}

\begin{proof}
Fix a fit of error $E_0\le1$ and choose a line as in
Theorem~\ref{thm:near}. Use the same integer noncommutative
rank $r$, so $dE_0\ge d-r$. If $r\le W$, the candidate $W$
in \eqref{eq:scan} suffices. Otherwise we will show that
\begin{equation}\label{eq:priced}
 2^{\,q-(b+q)W/r}\le
 \sqrt{d/r}\,(1+\sqrt{E_0}).
\end{equation}

\lead{External rank input.}
The free left shifts $L_j$ are free Haar unitaries in the group
trace. For a linear pencil without constant term or inverse letters,
\cite[Corollary 5.12(ii), free Haar case]{msy} identifies its
analytic rank with its inner rank. Thus $\sum_jY_j\otimes L_j=A$
has analytic rank $r$.
Analytic rank means the trace of the support projection of $A^*A$,
with ordinary matrix trace on the $d$ coordinates and normalized
group trace on the shifts. Equivalently, the spectral measure of
$A^*A$ in this convention has total mass $d$ and positive-axis
mass $r$.
\clearpage
\lead{Finite integer witnesses.}
Use the permutation substitutions of Lemma~\ref{free} with word
length tending to infinity. Write $h$ for their varying size,
$A_h=\sum_jY_j\otimes P_j$ and $s_h=\rank A_h$.
The spectral measures of $A_h^*A_h$ with trace divided by $h$
converge weakly to that of $A^*A$. Indeed each fixed moment
eventually agrees by word matching and all spectra lie in the
fixed compact interval $[0,(\sum_j\norm{Y_j}_{\rm op})^2]$.
Polynomial approximation proves the claimed convergence. The
positive half-line is open, so $\liminf s_h/h\ge r$. Conversely
a minimizing subspace in Theorem~\ref{thm:near}, tensored with
$\mathbb C^h$, gives $s_h/h\le r$. Hence $s_h/h\to r$.
This argument only takes a lower limit on the open set. Weak
convergence alone would not imply convergence of the mass at zero.

As in Theorem~\ref{line}, a nonzero $s_h$-minor and arithmetic-geometric
mean give
\[
 2^{\,q-(b+q)Wh/s_h}
 \le\frac{\norm{A_h}_F}{\sqrt{s_h}}
 =\sqrt{\frac h{s_h}}\left(\sum_j\norm{Y_j}_F^2\right)^{1/2}
 \le\sqrt{\frac{dh}{s_h}}(1+\sqrt{E_0}).
\]
Taking the limit proves \eqref{eq:priced} and then \eqref{eq:scan}
by taking the infimum. Moreover
$(b+q)(r-W)\le r(b+1+\tfrac12\log(d/r))\le d(b+1)$,
using monotonicity for $1\le r\le d$. This proves the allowance.
\end{proof}

\begin{cor}[Width-sensitive sufficient precision]\label{cor:precision}
Put $u=(d-W)/d$ for $W<d$. If
\[
 b+q\ \ge\ (W+1)\left(b+\log(1+\sqrt u)
                   +\tfrac12\log\frac d{W+1}\right),
\]
then $\max\{1-H_K,u\}\le E\le\min\{1,1-H_K+u\}$.
At full observation $E=u$ exactly.
\end{cor}
\begin{proof}
In Theorem~\ref{thm:scalar} the condition gives $J_{W+1}\ge u$. The expression inside
the positive part increases with $r$, so every larger candidate
also costs at least $u$. Apply Theorem~\ref{joint} for the upper bound.
\end{proof}

For $d=16$, $b=2$ and $W=15$, this sufficient total precision is
38 bits, compared with 113 from Theorem~\ref{thm:near}. Both are
sufficient tests for a specified split. Exact recovery already
requires 16 channels at every admissible split in this dimension.

\clearpage
\clearpage
\section{Three lines defeat the cyclic obstruction}\label{sec:triple}
The array in Section~\ref{sec:recovery} admits a lift that makes
every individual line dependent. We now rule out a width saving
for \emph{every} lift of this arrangement. The argument uses only
the first bit of the scaled coefficients. Fix the layout in this
section. The layout assigns a shift $\tau(k,l)$ to each network
cell and a different character to each occurrence of that shift.

\begin{prop}[A test on overlapping sets of lines]\label{prop:cover}
For a set $S$ of second output indices let
\[
 M_S(z)_{i,k}=\sum_{l\in S} z_l\mathbf1_{\{i=\tau(k,l)\}},
 \qquad r_S=\rank_{\mathbb F_2(z)} M_S(z).
\]
For any nonnegative weights $\omega_S$ satisfying
$\sum_{S\ni l}\omega_S\le1$ for every $l$, the fixed-layout
normalized squared error satisfies, when $b\ge n$,
\[
 E_{\rm layout}\ \ge\ \max\left\{1-H_K,\
 \frac{2^{-2b}}{d}\sum_S\omega_S(r_S-W)_+\right\}.
\]
In particular any one full-rank test forces exact width at least $d$.
\end{prop}
\begin{proof}
Fix the second input $j$. The matrix
$\sum_{l\in S} z_l DX_{ij,kl}$ in indices $i,k$ has rank at most
$W$ over the real rational function field. Each channel of
\eqref{routes} is a single outer product after these substitutions.
At a position $(i,k)$ where all involved returned entries are correct,
its coefficients are integral, and modulo two it agrees with
$M_S$ after translating $i$ by $j$ in the binary group.

There is a subtlety at finer precision: the remaining raw coefficients
scaled by $D$ need not be integers. Drop every \emph{column} $k$
with any inexact entry at this $j$ on the selected lines. On the
remaining columns the entire polynomial matrix reduces modulo two.
Deleting $s$ columns costs at most $s$ in binary rank. Thus at
least $(r_S-W)_+$ entries of this input slice are incorrect on $S$.
Sum with the indicated weights and then over the $d$ disjoint
slices. Each wrong entry costs at least $2^{-2b}/d^2$ after
normalization. This proves the estimate.
\end{proof}
This criterion depends only on the shift layout. It is unchanged
by permutation of the characters among the copies of a shift.
\clearpage
\begin{theorem}[Cyclic layouts at all moduli]\label{thm:cyclic}
Put $m_0=d/2$. Use cyclic numbering for the layout
\[
 \tau(k,l)=
 \begin{cases} k,& (l-k)\bmod d<m_0,\\
                l,&\text{otherwise}.
 \end{cases}
\]
For $b\ge n$ and every $q\ge1$, the width required for exact
recovery in this fixed layout is at least $d$. More generally the
error at width $W$ is at least
\[
 \max\{1-H_K,\ 2^{-2(b-n)}(d-W)_+/(3d)\}.
\]
\end{theorem}
\begin{proof}
Take the three lines indexed by $0,1,m_0$ with variables $a,b',c$.
For every $k$ outside this triple the column $k$ has a nonzero
diagonal polynomial, since the two antipodal lines $0,m_0$ cover
all $k$. Its other entries are supported on the triple. For $k$
in the triple all entries are on the triple. The remaining diagonal
block in that order is
\[
 \begin{pmatrix}
 a+b' & a & a\\
 0 & b'+c & b'\\
 c & 0 & c
 \end{pmatrix},
 \qquad \det=b'c(a+b'+c)\quad\text{in characteristic two}.
\]
Thus the whole determinant is nonzero. In fact $a=c=1$ and
$b'$ any element of $\mathbb F_4\setminus\mathbb F_2$ suffice:
every outside diagonal contains exactly one of $a,c$, and possibly
$b'$. Simultaneously rotating both labels and the shifts gives
$d$ full-rank triples. Every line belongs to three of them.
Use weight $1/3$ for each in Proposition~\ref{prop:cover}.
\end{proof}

\lead{Which upper bound is available?}
The cyclic layout is prescribed. The width-$d$ construction of
Theorem~\ref{joint} uses a different layout. It proves an upper
bound for the unrestricted problem, but does not establish that
this fixed layout itself admits a width-$d$ fit. Accordingly the
display above is a one-sided estimate. At $b=n$ it is within a
factor three of the unrestricted full-observation construction,
not necessarily of the optimum for this layout.

\lead{A way for the binary test to fail.}
Partition the array into $D$ by $D$ blocks and give each block a
distinct shift. The $D$ identical rows of shift labels in a block
row force $r_S\le D$ for every $S$, and similarly after transposition.
Theorem~\ref{thm:exact} still forces width at least $d$ there
since each line has only $D<2^p$ copies of any shift. The two tests
use complementary information.

\clearpage
\clearpage
\section{When one line uses every channel}\label{sec:global}
What if one line uses up the entire width? Then the same combinations
cancel the second bank on every parallel line. We prove this for all
dimensions. Width 59 illustrates what the test sees before the stronger
count in Section~\ref{sec:weighted} excludes it altogether.

\begin{lemma}[A common kernel]\label{lem:global}
Assume exact recovery and $m+v\le W<d$. If a fixed-$l$ line has
$\sum_\tau r_p(H_{A_{\ell,\tau}})=W$, then $m+v=W$ and the joint
kernel $U_0=\bigcap_{\nu=1}^v\ker D^\nu$ in the $k$ coordinate has
dimension $d-v$. For every $l$, let
$X_l(u)=\sum_k u_k DX_{:,:,k,l}$. Then
\[
 X_l(U_0)\ \subseteq\ \operatorname{span}_{\R}\{A^1,\ldots,A^m\}.
\]
The assertion holds with the roles interchanged for a fixed-$k$ line.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{lem:common}, which needs only the
Smith count $W$. Write $\mathcal B$ for the ordinary span of the
$W$ normalized raw matrices on the witnessing line. The recovery
argument there puts \emph{every} matrix whose contracted columns
lie in the contracted image in $\mathcal B$. In particular all raw
matrices on that line and all $A^\nu$ belong to $\mathcal B$.

The $Wd$ independent contracted columns exhaust all the generating
blocks, so $m+v=W$. The $C^\nu_{:l}$ are independent on this line.
The $A^\nu$ are independent and their span meets the space of
matrices with image in $\operatorname{span}\{C^\nu_{:l}\}$ only
in zero. Indeed contraction of any such intersection would give
a dependence of the generating blocks. Thus the dimension occupied
by the second-bank residuals in $\mathcal B$ is at most $W-m=v$.
Since the $C^\nu_{:l}$ are independent, this residual dimension is
the rank of the vertical stack of the $D^\nu$. Conversely if that
stack had rank less than $v$, the raw span on this line would have
dimension less than $m+v=W$, contrary to the normalized columns.
This proves the dimension assertion. The inclusion on every other
line follows from the same $D^\nu$ being used there.
\end{proof}
\clearpage
\begin{theorem}[Necessary structure of a width-59 fit]\label{thm:59}
At $d=64$, $q=1$, $b\ge3$, any exact fit of width at most 59
must satisfy all the following conditions.
\begin{enumerate}
\item Each of the 128 lines has a unique shift with a binary
dependence. Each shift plays this role on exactly two lines.
\item Each such group has 32 or 33 cells and binary nullity six.
The sum of the Smith cutoff ranks on every line is exactly 58.
\item Both stacks of the second-bank factors over the output
index have rank at least $v+2$ for second-bank width $v$.
\end{enumerate}
In particular a layout violating any of the first two conditions
needs at least 60 channels.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:quad} gives $m+v=59$. The following table gives
the minimum sizes supporting $j$ independent binary dependences.
Only the lower bounds are needed. They follow from the binary
generalized weights \cite[Theorem 5.10]{hp}. Add one to the first
seven nonnegative integers of binary weight at least four.
\[
\begin{array}{c|rrrrrrr}
j&1&2&3&4&5&6&7\\\hline
\text{size}&16&24&28&30&31&32&40
\end{array}
\]

\lead{Step 1. The two large groups of each shift.}
Every line has total nullity at least five by Lemma~\ref{lem:lineexact}.
Truncate the nullity of each group at five. On each line the sum
still reaches five. For each shift the sum across lines is at most
ten, with equality only for two groups both reaching five.
Indeed five positive groups require $5\cdot16-6>64$ cells.
For four groups all nullities must be one, since $24+3\cdot16-4>64$.
For three groups the two largest cannot jointly reach three and
two respectively, since $28+24+16-2>64$. Thus three groups
contribute at most seven. One or two groups give the claimed cap.

Since $128\cdot5=64\cdot10$, all bounds are equalities.
Each line has one contributing group and each shift has two.
Both groups have at least 31 cells and hence at most 34 cells,
allowing for a shared cell. Their nullities are five or six.
\clearpage
\lead{Step 2. Three parallel lines.}
Choose three parallel fixed-$l$ lines with distinct contributing
shifts, possible since each shift contributes twice. A shift has
at most three cells outside its two large groups, whose union has
size at least $31+31-1$. If it contributes on a selected line,
it occupies at most $34+3+2=39$ selected cells. Its other large
group meets the other two lines at most once each. Otherwise it
occupies at most $3+6=9$ cells. Thus the combined 192 raw columns
have real nullity at most $3\cdot6=18$.

To justify the last step, an integral matrix of rational nullity
$z$ has $z$ independent integral kernel vectors modulo two by
saturation of its integer kernel. Restricted to each shift, their
coefficients are binary dependences: apply the inclusion-exclusion
identity of Lemma~\ref{lem:binary} to the congruence modulo $2^p$,
dividing by at most $2^{p-1}$. Constant signs disappear. Thus the
sum of the binary nullities bounds the rational nullity, which
equals the real one.

Suppose the stack of the $D^\nu$ has rank at most $v+1$.
Choose $U_0$ of dimension $64-v-1=m+4$ in its kernel.
The three-line map on $U_0^{\oplus3}$ has image dimension at most
$m$ since the first bank is common. Hence $3(m+4)-m\le18$,
giving $m\le3$.

\lead{Step 3. One pivot set for all parallel lines.}
We need $m+4$ positions testing $U_0$ injectively even after
reduction. The factors are real, so we cannot assume that $U_0$
has a rational basis. Instead choose the pivots by a common valuation.
\clearpage
Extend the dyadic valuation from $\mathbb Q$ to the field generated
by the real factors \cite{valuation}. Denote its ring by $\mathcal O$,
maximal ideal by $\mathfrak m$ and residue field by $\kappa$.
This field has characteristic two and can be larger than $\mathbb F_2$.
For a matrix of basis columns of $U_0$ choose a nonzero maximal
minor of least valuation. Call its row set $P$. Multiplying the
basis on the right by the inverse of this minor gives the identity
on $P$ and integral entries elsewhere by Cramer's rule. Thus
reduction preserves dimension, and $P$ tests the reduced space
injectively. More explicitly, each other entry is a ratio of
minors with denominator of least valuation. The same set $P$
serves every line.

On each line the restriction of $X_l$ to $U_0$ has kernel of
dimension at least four. Apply the same minor argument to a
four-dimensional subspace of this kernel. Its reduction is inside
the reduction of $U_0$, since integral vectors in $U_0$ have
integral coordinates in the basis normalized on $P$. Each reduced
vector is supported on the unique contributing group of this
line. Indeed the same inclusion-exclusion argument works over
$\mathcal O$: after division by $2^j$ for $j<p$ the error still
lies in $\mathfrak m$. Binary ranks are unchanged on extending
to $\kappa$. It follows that at least four positions of $P$ must
belong to that group on every line.

This requires at least $64\cdot4=256$ incidences. But at a
fixed position $k$ its perpendicular line already has at least
31 cells in its own contributing group. At most one of these
can belong to the contributing group of the parallel lines,
since this shift contributes on just two lines altogether.
Each pivot accounts for at most $64-31+1=34$ incidences.
There are at most seven pivots, giving at most 238, a contradiction.
The same proof after transposition deals with the other stack.

\lead{Step 4. Excluding saturation.}
If the Smith sum ever reached 59, Lemma~\ref{lem:global} would
give a stack of rank $v$. All Smith sums are thus at most 58,
so all binary nullities equal six and the Smith sums equal 58.
The size bounds sharpen to 32 and 33. This proves all claims.
\end{proof}
\clearpage
\section{A bound for all smaller moduli}\label{sec:merge}
Suppose $1\le q\le n-2$. Put $p=n+q$, $M=2^p$, $N_0=d/2$ and
\[
 H=\sum_{i=0}^{n-q-1}\binom{2n-1}{i}.
\]
Here $H$ counts the dependences supported on a half cube and is
unrelated to the observation ceiling $H_K$.

\begin{theorem}[Half-cube bound]\label{thm:half}
Every exact fit under arbitrary output permutations and lifts requires
\[
 \boxed{\qquad W\ge d-H+1 .\qquad}
\]
If $W\le d-H$, at least $d/2$ cells must be incorrect.
More precisely, with $t=d-W\ge H$ and $b\ge n$, the relative
error is at least $2^{-2b}(t-H+1)/(2d)$.
\end{theorem}

For $q=n-2$ the exact-width bound reproduces
Theorem~\ref{thm:quad}. The new range starts at $n=4$, $q=1$.
For a freely split total bit budget the weakest lower bound
is obtained at $q=1$. A choice with $b<n$ cannot recover the task.

\begin{center}
\begin{tabular}{rrrrr}
\toprule
$d$ & $q$ & Theorem~\ref{thm:exact} & Theorem~\ref{thm:half} & construction\\
\midrule
64&1&53&59&64\\
256&1&210&228&256\\
1024&1&831&895&1024\\
4096&1&3303&3535&4096\\
\bottomrule
\end{tabular}
\end{center}

\lead{A profile for dependence spaces.}
For any integer $a\ge1$ and $x\ge0$, write
$g_a(x)=\#\{0\le i<x:\operatorname{wt}_2(i)\ge a\}$, where
$\operatorname{wt}_2$ is the number of ones in the binary expansion.
On a cube large enough to hold $x$ points, the greatest possible
nullity of the binary tests of degree below $a$ on those points is
$g_a(x)$. Indeed the dual code consists of functions of degree at
most the cube dimension minus $a$, as in Theorem~\ref{thm:quad}.
The binary specialization of \cite[Theorem~5.10]{hp} says that
on $m$ bits, $d_j(\mathrm{RM}(m-a,m))=1+i_j$ where $i_j$ is
the $j$th nonnegative integer of weight at least $a$, starting
with $j=1$. Thus $d_j\le x$ exactly when $j\le g_a(x)$. An initial binary segment attains it: for each index
of weight at least $a$ the indicator of all its submasks is a
dependence, and these vectors have distinct last nonzero entries.
\clearpage
\begin{lemma}[Merging with overlap]\label{lem:merge}
Write $g=g_p$ and $N_0=2^{2n-1}$. Then $g(N_0)=H$, and
\begin{align*}
 g(x)+g(y)&\le g(x+y-M/2) && (y\ge x\ge M),\\
 g(x)+g(y)&\le H+g(x+y-N_0) &&
       (0\le x,y\le N_0,\ x+y\ge N_0).
\end{align*}
Also each $g_a$ is superadditive.
\end{lemma}
\begin{proof}
Disjoint supports give superadditivity in a sufficiently large
cube. For $0\le u\le y$, take the initial segments of sizes
$u,y$ in opposite halves, using the same ordering within the
halves. Dependences at level $p$ on the larger segment extend
by zero. Each dependence at level $p-1$ on the smaller segment
can be copied onto both halves. Tests not using the new coordinate
cancel in pairs, and the others reduce to degree below $p-1$.
The two families are independent by restriction to the smaller
half. This gives $g(y+u)\ge g(y)+g_{p-1}(u)$.
Take $u=x-M/2$. Subtracting $M/2$ from an index of weight at
least $p$ loses at most one set bit, so
$g_{p-1}(u)\ge g(x)$.

For the second assertion reflect the indices in $[0,N_0)$ by
$i\mapsto N_0-1-i$. Complementing the $2n-1$ bits yields
\[
 H-g(N_0-s)=s-g_{2n-p}(s).
\]
Indeed a reflected integer of weight at least $p$ corresponds
to one of weight at most $2n-1-p$. The right side is subadditive
by superadditivity of $g_{2n-p}$. Apply this with
$s=N_0-x$ and $N_0-y$. The same reflection proves $g(N_0)=H$.
\end{proof}

\lead{Why the overlap matters.}
A shift occurs on a set of $d$ cells. A cell can be counted on
both a row and a column, so adding the sizes of the contributing
groups can exceed $d$. A single merge in Lemma~\ref{lem:merge}
removes $M/2$ units of size without losing any of the allowable
nullity. This pays for the crossings before the final count.
\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:half}]
For one shift, list the sizes $x_1,\ldots,x_k$ of the retained
groups with positive binary nullity on rows and columns. We have
\[
 x_i\ge M,\qquad k\le 2d/M\le M/2,\qquad
 \sum_i x_i\le d+\lfloor k^2/4\rfloor.
\]
The last term counts possible crossings. We bound the sum of
the individual nullities truncated at $a=\max\{H+1,t\}$ by
$a+H-1$. Replace each charge by $\min\{a,g(x_i)\}$.

While $k\ge4$, merge the two smallest sizes $x,y$ into
$x+y-M/2$. Their sum is at most
$2d/k+k/2\le N_0+M/2$, so the new size lies in $[M,N_0]$.
By Lemma~\ref{lem:merge} no charge is lost and the new charge
does not hit the cap. The total size bound persists since
$\lfloor k^2/4\rfloor-\lfloor(k-1)^2/4\rfloor
=\lfloor k/2\rfloor\le M/2$.

There remain at most three sizes of sum at most $d+2$. If any
charge is at least $H+1$, its size is at least $N_0+M/2$ since the
first index of weight $p$ after the half boundary is
$N_0+2^{p-1}-1$. The remaining sizes sum to less than $N_0$,
so their total charge is at most $H-1$ by superadditivity and
$g(N_0-1)=H-1$. Otherwise clip each size to $N_0$ without
changing the charges. Replace two nonboundary sizes by their sum
and zero if the sum is at most $N_0$, or by $N_0$ and the excess
otherwise. Neither operation lowers total charge. At the end
there are at most two full halves, and any remainder beyond two
halves is at most two and costs zero. This proves the cap.

Sum over shifts to get
$\sum_\ell\min(a,\delta_\ell)\le d(a+H-1)$.
If $t=H$ then at most $d$ lines are saturated, so
$2e+2dH\ge2dH+d$ by Lemma~\ref{lem:second}. For $t>H$ each
line pays at least $t$ including discards, giving
$2e+d(t+H-1)\ge2dt$. If no cell is exact the estimate is
immediate. Each incorrect cell costs at least $2^{-2b}/d^2$.
This proves the stated bounds.
\end{proof}
\clearpage
\subsection{Rigidity at the lower endpoint}\label{sec:endpoint}
The compatibility argument of Section~\ref{sec:global} extends
to every $1\le q\le n-2$. Put $N_0=d/2$ as above.
\begin{cor}[Endpoint restrictions]\label{cor:endpoint}
If an exact fit achieves $W=d-H+1$, every line must have a
unique contributing shift, of size $N_0$ or $N_0+1$ and nullity
$H$. Each shift contributes on exactly two lines. All line Smith
sums must equal $d-H$, and both second-bank stacks must have
rank strictly greater than $v$.
\end{cor}
\begin{proof}
First truncate the charge of each group at $H-1$. For one shift
we claim that a total of $2(H-1)$ or more requires exactly two
groups contributing $H-1$ each. Repeat the size merges in the
proof of Theorem~\ref{thm:half} while $k\ge4$. The merged size is
at most $N_0-M/4$ since $k/2\le M/4$. Its charge is at most
$H-2$ because the last two integers before $N_0$ have weight
at least $p$. No truncation loss occurs.

With three remaining groups their total size is at most $2N_0+2$.
If any two sizes sum to at most $N_0+M/2-2$, merge those two:
their combined charge is at most $H-2$. Otherwise each size
is at most $N_0+3-M/2\le N_0-2$. For the two largest sizes
$x,y$ and smallest $z$, put $w=x+y-N_0>0$. The second part of
Lemma~\ref{lem:merge} gives
\[
 g(x)+g(y)+g(z)\le H+g(w)+g(z).
\]
If $w<M$, then $g(w)=0$. Otherwise merge $w,z$ to obtain the
upper bound $g(w+z-M/2)$ on their two charges. In either case
the last two charges sum to at most $g(N_0-3)\le H-3$ since
$M\ge16$ and the three final indices have weight at least $p$.
Thus three or more groups cannot attain $2(H-1)$. This proves
the claim.

\clearpage
As each line needs at least $H-1$ after truncation, both counts
are tight. There are two contributing groups of each shift and
one on each line. Their sizes are at least $N_0-1$ by the weight
profile and at most $N_0+2$ by the one possible intersection.
For two parallel lines with distinct contributing shifts, either
large combined group has size at most $N_0+7$: at most three
copies lie outside its two contributing lines and at most two
more are at intersections with the other selected line. Every
other combined group has size at most ten. Since
$N_0+7<N_0+M/2$ and $10<M$, the two-line nullity is at most
$2H$ by the same integral argument as in Section~\ref{sec:global}.

If one stack had rank at most $v$, its kernel would contain
a subspace of dimension $m+H-1$. On two parallel lines the
nullity would be at least $m+2(H-1)$, so $m\le2$. Applying the
common pivot argument to all parallel lines would then require
\[
 d(H-1)\le(H+1)(N_0+2).
\]
This fails for $d\ge64$ and $H\ge6$. Lemma~\ref{lem:global}
therefore excludes a Smith sum equal to the width. Each group
must have nullity at least $H$, hence size at least $N_0$.
The other group of that shift has the same minimum, so neither
exceeds $N_0+1$. The weight profile bounds nullity by $H$, proving
the assertion.
\end{proof}

\lead{What is still feasible under these tests?}
In the cyclic arrangement every contributing set is an affine
hyperplane. Its binary nullity is $H$ and its Smith cutoff rank
is $N_0-H$ by the order-$N_0$ Walsh diagonal. Every remaining
character on that line has its own shift. The line counts are
therefore exactly those required by Corollary~\ref{cor:endpoint},
yet Theorem~\ref{thm:cyclic} rules out any width saving. The next
section addresses an arrangement where repeated shift rows and
columns make the first-bit version of that mixed test fail.

\clearpage
\clearpage
\section{A second-bit test for paired lines}\label{sec:paired}
The restrictions in Theorem~\ref{thm:59} allow pairs of identical
rows and columns in the shift array. Such pairs make every
first-bit mixed test of Proposition~\ref{prop:cover} singular.
We give a criterion which can nevertheless certify full width.

Write $k=(u,e)$ and $l=(v,f)$ with $u,v$ cyclic modulo $L=d/2$
and $e,f\in\{0,1\}$. Separate the $d$ shifts into two lists
$R_u,S_v$ of length $L$. Put
\[
 \tau(k,l)=\begin{cases}
 R_u & (v-u)\bmod L<L/2,\\
 S_v & \text{otherwise}.
 \end{cases}
\]
A shift occurs on two parallel half-lines, each of size $L$.
Choose one value $f_v$ in each column pair and fix one second
input $j$. For the two values of $e$ the scaled target entries
on the supporting input $i=j+\tau$ have signs. Let $\eta_{uv}$
be zero if the signs agree, one if they differ. The addition in
the support condition is binary, independent of the cyclic layout.

\begin{prop}[Paired columns]\label{prop:pair}
Suppose on the $R_u$ cells $\eta_{uv}$ is constant in $v$ for
each $u$, say $\epsilon_u$. Form a binary matrix
\[
 B_{vu}=\mathbf1_{\{\tau=S_v\}}(\eta_{uv}+\epsilon_u).
\]
Then exact recovery requires $W\ge L+\rank_{\mathbb F_2}B$ at
every admissible precision and for every lift.
\end{prop}
\begin{proof}
Contract $DX$ at $j$ against variables $z_v$ on the chosen lines
$(v,f_v)$. The resulting matrix with rows $i$ and columns $(u,e)$
has rank at most $W$ by \eqref{routes}. Replace the second column
of each pair by half its difference from the first. These columns
are integral polynomials. Since $p\ge2$, reduction modulo two
now records exactly $\eta_{uv}$ on the supporting row and zero
elsewhere. Add $\epsilon_u$ times the first column. The modified
second columns vanish on the $R$ rows. On the $S$ rows they form
$\operatorname{diag}(z_v)B$. The first columns on the $R$ rows
form a diagonal matrix with nonzero polynomial entries. This proves
the bound by a nonvanishing minor. The argument uses the actual sign
of the task, including the constant sign induced by its shift.
\end{proof}
\clearpage
\begin{cor}[A family beyond the binary tests]\label{cor:family}
For every $n\ge3$ the paired layout admits an explicit character
assignment requiring at least $d$ channels for every $q\ge1$.
At $d=64$, $q=1$, this layout has Smith sum 58 on every line,
and both orientations of Proposition~\ref{prop:cover} give at
most 32 for every choice of lines.
\end{cor}
\begin{proof}
Use the digits $(s,t)$ for shifts, $(\beta,\alpha)$ for characters
as in Section~\ref{sec:walsh}. Split the shifts according to the
first bit of $t$, zero for the $R$ list and one for $S$.
Within each list use increasing binary order. On each shift assign
the first bit of $\beta$ to be the half-line bit, $e$ on $R$
and $f$ on $S$. Thus each half-line uses one affine hyperplane
of characters. Take $j=0$ and $f_v=0$. At the supporting input
the sign is $(-1)^{t\cdot\alpha}$.

Choose the first $u_0$ with $t\ne0$ in the $R$ list.
For $R_u$ use the same ordering of the free bits on both
half-lines, by increasing $(v,f)$ and increasing free bits. On
the $e=1$ half of $R_{u_0}$ flip one $\alpha$ bit where $t$ is
one, taking the first such bit. This makes
$\epsilon_u=\mathbf1_{u=u_0}$.

Write $r=L/2$. In row $v$ of $B$ the available positions are
$u=v+1,\ldots,v+r$ cyclically. Put a one at $u=v+r$ and also
at $u=v+1$ if $u_0$ is outside that interval. All other entries
are zero. The desired values $\eta_{uv}=B_{vu}+\epsilon_u$ on
the available positions have even weight, either zero or two.
This parity condition matters since each $S_v$ half-line has an
even number of negative signs. To realize the prescription on
$f=0$, assign one positive and one negative character to each
position requiring opposite signs. Pair the remaining characters
within each sign. Both sign lists initially have size $L/2$, so
the counts suffice. Process opposite pairs first, then positive
pairs and then negative pairs, taking positions and available
characters in increasing order within each class. Use increasing
order on the $f=1$ half.

The rows containing $u_0$ in their available interval have just
the pivot at $v+r$. Process these first. The remaining rows have
$v=u_0,\ldots,u_0+r-1$ cyclically. In this order their other
one at $v+1$ is the pivot of row $v+1-r$, already processed.
Hence $B$ is invertible. Proposition~\ref{prop:pair} proves the
claim. At dimension 64 the half-cube character block has Smith
count $1+5+10+10=26$ and the other 32 cells form distinct
character pairs with two surviving directions each. Identical
shift rows and columns give the first-bit bound.
\end{proof}
This example is a lower bound on a prescribed layout. Arbitrary
character assignments on that layout are not covered.

\clearpage
\section{How many directions can the same channels hide?}\label{sec:weighted}
Take one output line. A direction missed by the first bank must pass
through the second bank. Take two parallel lines. The first bank still
has the same $m$ matrices, while the second can now use two spaces of
dimension at most $v$ each. We will count what fits in their sum.

\lead{Notation for the proof of Theorem~\ref{thm:sixty}.}
Scale by $D$ and arrange the target in network order. At an exact
fit the raw table now has integral entries and agrees with the target
modulo $2^p$ by \eqref{eq:res}. Each cell is supported on
$j=i+\tau$, with a sign given by a character of $i$ up to a constant.
Each shift $\tau$ occurs $d$ times with distinct character labels.

For a set of labels $A$, let $H_A$ be the matrix of the corresponding
sign columns, evaluated on all inputs. The Smith cutoff rank
$r_p(H_A)$ counts its invariant factors not divisible by $2^p$.
The space $V_A$ of the same dimension records the surviving binary
functions after dividing out powers of two. The construction is on
page~\pageref{lem:binary}. Translation of inputs preserves $V_A$.

The binary test $h_p(A)$ counts independent evaluations of monomials
of degree $<p$ on $A$. Write $|A|-h_p(A)$ for the binary nullity.
Lemma~\ref{lem:binary} gives $h_p(A)\le r_p(H_A)$. The profile
$g_p(x)$ on page~\pageref{thm:half} gives the largest possible
nullity for $x$ labels. These are the only two local facts we need.

\lead{Why count directions separately?}
On one line with 58 surviving directions, the ordinary test gives
$m+v\ge58$. If $v=32$ and $d=64$, we will show that the second bank
can absorb at most half the directions. Thus $m\ge29$, even if the
32 channels concentrate on the largest group. Concentration has a
further cost. A matrix confined to one shift has just one possible
entry per column. Hiding it requires an entire coordinate axis for
each nonzero row.

\lead{Proof guide.}
The next two pages prove the two counting rules. We then combine
lines for general $d$. In dimension 64 the argument becomes more
precise. Two lines force $v$ up, one short group limits what that
many channels can hide, and a finite comparison finishes the proof.
The argument does not assume that a line exhausts the width bound.

\lead{Why stop at 63?}
For a half-cube group and 32 singleton shifts, take $v=32$.
Then $R=58$, $r=26$, $L=1$, and the support bound below permits
$b_*=11$. The strengthened test gives
$m\ge29+25(1/2-11/26)=30+12/13$. It allows $m=31$.
This is a limitation of the inequality. It does not construct a
network. One needs further constraints on which subspaces can
occur together.
\clearpage

\subsection{Eliminating the first bank on several lines}
Choose $s$ parallel lines. For each shift take the union $A_i$ of
its character labels on the chosen lines. Discard empty groups and
order the rest by increasing $r_i=r_p(H_{A_i})$. Write $u$ for their
number, $R=\sum_i r_i$ and $a=\min(d,sv)$.

\begin{lemma}[Weighted count]\label{lem:weight}
Every exact realization satisfies
\[
                   m\ge (1-a/d)R .
\]
If the largest group by rank has rank $r$ and all others have rank
at most $L<r$, let $b_*$ bound the dimension of a subspace of
$V_{A_u}$ supported on at most $a$ coordinates, over any extension
of the binary field. Then
\[
 m\ \ge\ (1-a/d)R+(r-L)\max\{0,a/d-b_*/r\}.
\]
\end{lemma}

\begin{proof}
Fix $s$ values of $l$ in \eqref{routes}. For each cell the matrix
$DX_{:,:,k,l}$ lies in the span of the $m$ matrices $A^\nu$ plus
a matrix with image in
\[
       V=\operatorname{span}\{C^\nu_{:l}:l\text{ chosen},\ 1\le\nu\le v\}.
\]
For fixed $k$ instead, transpose the matrices and exchange $C,D$.
In both cases $\dim V\le a$.

Within each group apply the Smith column operations of
Section~\ref{sec:recovery} to these integral matrices. Divide the
retained columns by their respective powers of two. The lift error
is divisible by $2^p$, so the resulting $R$ matrices are integral.
Their reductions have disjoint shift supports across groups. Within
group $i$ they form a basis of the functions $V_{A_i}$ on the
positions $(x,x+\tau_i)$, where $\tau_i$ is the shift.

The linear combinations cancelling all first-bank coefficients form
a space of dimension at least $R-m$ in the $R$ coefficient coordinates.
Every such combination has image in $V$. We need this inclusion
after reduction, even if the original factors are irrational.
Extend the two-adic valuation to the field generated by the factors
using a valuation ring dominating $\Z_{(2)}$ \cite{valuation}.
For each of the two spaces (the coefficient kernel and $V$), take
a full-column basis and choose a nonzero maximal minor of least
valuation. Make that row submatrix the identity by a basis change.
\clearpage
By Cramer's rule all basis entries are integral in the valuation
ring. Reduction preserves both dimensions. An integral vector in
$V$ has integral coordinates in this basis, read off on the identity
rows. Applying this to each column of each kernel combination proves
the desired inclusion over the residue field $\kappa$.
Thus a subspace $J$ of $\bigoplus_i V_{A_i}$ over $\kappa$ has
dimension at least $R-m$, and all its matrices have image in
one space $\bar V$ of dimension at most $a$.

\lead{Count the same ranks twice.}
Let $J_i$ consist of elements of $J$ vanishing in groups before $i$,
and let $k_i$ be the dimension of their projection onto group $i$.
Then $\sum_i k_i=\dim J$. For every starting index $t$ we claim
\[
              \sum_{i=t}^u k_i/r_i\le (u-t+1)a/d.                 \tag{*}
\]
Fix an input column $j$. Evaluate the matrices of $J_t$ on this
column. For each $i\ge t$ whose projected functions from $J_i$
are active at $j+\tau_i$, pick a witness in $J_i$. Its first nonzero
entry in shift order is at $i$. The witnesses are independent.
A projected space of dimension $k_i$ is active on at least $dk_i/r_i$
points. Indeed, choose $r_i$ evaluation points determining $V_{A_i}$.
Every translate still determines it by translation invariance.
Each translate meets the active set at least $k_i$ times. Average
over translates. Thus the sum of evaluation ranks over $j$ is at
least $d\sum_{i\ge t} k_i/r_i$.

Conversely, choose at most $a$ coordinates determining $\bar V$.
For each $j$ only those among $j+\tau_i$ with $i\ge t$ can contribute
to the rank. Each determining coordinate occurs $u-t+1$ times as
$j$ varies. This proves (*).

Multiply (*) by $r_t-r_{t-1}$ with $r_0=0$ and sum. The left side
is $\dim J$, the right side $aR/d$. For the refinement, $J_u$ lives
on a single shift. Each active row forces its coordinate vector
into $\bar V$ by evaluating the corresponding column. Hence
$k_u\le b_*$. The last inequality in (*) has slack at least
$(a/d-b_*/r)_+$ and multiplier at least $r-L$.
\end{proof}

\lead{Where sharing enters.}
If each line could choose its own first bank, eliminating it would
cost up to $sm$ dimensions. Here it costs only $m$.
\clearpage
\subsection{Free bit allocation in any dimension}
\begin{proof}[Proof of Theorem~\ref{thm:sixty}, part 2]
Take an optimal realization of width $m+v=d-t$, possible with
$t\ge0$ by the construction of Theorem~\ref{joint}. In fact $0\le t<H<d/2$ by
Theorem~\ref{thm:half} and the definition of $H$. The counting
argument in Theorem~\ref{thm:half}, with truncation at $H+1$,
gives $\sum_\ell\min(H+1,\delta_\ell)\le2dH$ over the $2d$ lines.
Here $\delta_\ell$ is the sum of binary nullities on a line.
This count depends only on the layout. Some line has
$\delta_\ell\le H$, hence $R\ge d-H$ by Lemma~\ref{lem:binary}.
Lemma~\ref{lem:weight} on that line gives
\[
               d-t-v\ge(1-v/d)(d-H),\qquad t\le H(1-v/d).
\]
Now choose any $s$ parallel lines. The space of degree $<p$
polynomials on the label cube has dimension $R_0$. Translate a set
of $R_0$ determining points uniformly. Its expected intersection
with $A_i$ has size $R_0|A_i|/d$. On every such intersection
evaluation is independent. Hence $r_i\ge h_p(A_i)\ge R_0|A_i|/d$.
As $\sum_i |A_i|=sd$, we have $R\ge sR_0$ and
\[
                 d-t-v\ge (1-sv/d)sR_0.
\]
The inequality is automatic when $sv>d$. Since $R_0>d/2$, this
implies $v/d\ge(sR_0-d+t)/(s^2R_0-d)$. Substitution gives the
claimed bound. At $q=1$, symmetry of binomial coefficients and
the central binomial estimate give $R_0/d\to1/2$ and $H/d\to1/4$.
Taking $s=2$ gives the result.
\end{proof}
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$d$ & $H$ & $R_0$ & lower bound ($s=2$) & upper bound\\
\midrule
64 & 6 & 42 & 60 & 64\\
256 & 29 & 163 & 234 & 256\\
1024 & 130 & 638 & 924 & 1024\\
4096 & 562 & 2510 & 3663 & 4096\\
\bottomrule
\end{tabular}
\end{center}
\lead{What the bit budget buys.}
The table takes $q=1$. By Section~\ref{sec:model} it applies to
every free split with $B\ge n+1$. Below any proved width threshold,
at least one coefficient misses by a grid step, so
$E_U^*\ge 2^{-2(B-1)}/d^2$. This bound detects failure of exact
recovery. It can be very small.
\clearpage
\subsection{What 62 channels would force}\label{sec:cut}
\begin{proof}[Proof of Theorem~\ref{thm:sixty}, part 1]
Pad a hypothetical narrower fit by zero channels so $m+v=62$.
Here $p=4$. With $v=0$ the weighted count on all lines of one
orientation gives $m\ge64\cdot42$. Thus $v>0$. On each line,
$R\ge64-\delta_\ell$, and the weighted count gives
\[
                 (64-v)\delta_\ell\ge128.
\]
In particular every line needs at least three binary dependences.

\lead{One large group per line.}
Truncate the nullity of each shift group on each line at three.
For a fixed shift the positive groups have sizes at least 16,
and $k$ such groups use at most $64+\lfloor k^2/4\rfloor$ positions
counted with multiplicity. Indeed $a$ rows and $k-a$ columns
can double-count at most $a(k-a)\le\lfloor k^2/4\rfloor$ cells.
Each orientation uses at most $64/16=4$
disjoint groups. For $5\le k\le8$, $16k>64+\lfloor k^2/4\rfloor$,
so $k\le4$. The minimum sizes for nullities 1 through 7 are
\[
                         16,\ 24,\ 28,\ 30,\ 31,\ 32,\ 40
\]
by Section~\ref{sec:merge}. Four groups contribute four since
$24+3\cdot16>68$.
Three groups contributing six need at least
$\min(28+24+16,3\cdot24)=68>66$ positions. Thus each shift
contributes at most six, with equality only for two groups of
nullity at least three. Since $128\cdot3=64\cdot6$, equality holds
everywhere. Every positive group now contributes three. Thus each
line has exactly one, called large below. Each shift has two, both
of size between 28 and $65-28=37$, hence nullity at most six.
Consequently $128\le6(64-v)$ gives $v\le42$.

\lead{Two lines force the second bank to be wide.}
Choose two parallel lines with different large shifts. This is
possible since a shift is large on only two lines. Each of these
two shifts has at most $64-28+2=38$ cells in their union, since its
other large group meets the union in at most two cells. Every
other shift has at most $64-2\cdot28+1+4=13$ cells there, allowing
one crossing and four intersections. Only the first two shifts
can lose rank and each loses at most six. Thus
\[
                    62-v\ge(1-2v/64)116,\qquad v\ge21.
\]
If $v\ge22$, every large group has nullity at least four and size
at least 30. On a single line each other shift therefore occupies
at most $64-2\cdot30+1+2=7$ cells. For $v=21$ the same count
with 28 gives 11. Denote these upper bounds by $L$.
\clearpage
\lead{The smallest large group.}
Two large groups for one shift have total size at most 65.
Choose one of size $x\le32$, and write $h$ for its binary nullity,
$r$ for its Smith cutoff rank and $A$ for its labels. Then
\[
 3\le h\le6,\qquad y_h\le x\le32,\qquad x-h\le r\le x,\qquad
 (y_3,y_4,y_5,y_6)=(28,30,31,32).
\]
All other groups on this line have full rank, so $R=64-x+r$.
The weighted count requires $(x-r)(64-v)\ge128$. We must bound the
dimension $b_*$ that can be confined to $v$ coordinates of $V_A$.

Every function of $V_A$ has Boolean degree at most three. Indeed
each character is $\prod_{j:a_j=1}(1-2x_j)$ on the Boolean cube.
In an integral combination divided by eight, coefficients of degree
four and above are even. All coefficients are integral by
inclusion-exclusion on the integral values. Thus for $h=3$ we may
use $b_*=g_3(v)$ by Section~\ref{sec:merge}. Ranks of restrictions
are unchanged by field extension.

\lead{For $h\ge4$, at least $y_h$ labels lie in one affine hyperplane.}
Extend the binary dependences by zero. They form an $h$-dimensional
space of quadratic words on six bits, by duality as in
Theorem~\ref{thm:quad}. A nonzero word has weight 16 or at least
24. At weight 16 it is the indicator of an affine four-flat.
To see this, split the alternating polar form into pairs by choosing
a pair with pairing one and recursing on its orthogonal complement.
Up to a linear change the polynomial is a sum of $j$ disjoint
products plus an affine function. Translations absorb the linear
terms on paired variables. A remaining linear term gives weight
32. Otherwise the signed sum factors, with each pair contributing
two, giving weights $32\pm2^{5-j}$. Weight 16 requires one pair.

The sum of all weights is at most $32\cdot2^{h-1}$, only 16 above
$16(2^h-1)$. At most two nonzero words are exceptional. A linear
functional equal to one on both exceptions exists since distinct
nonzero binary words are independent (use any nonzero functional
if there are none). Its kernel contains a three-dimensional space
with every nonzero word of weight 16.
\clearpage
Let $P_1,P_2,P_3$ be the supports of a basis of that space. Each
pair meets in eight points since their sum has weight 16.
The first two span an affine five-flat $P$. Since $P_3$ meets
$P_1\triangle P_2$ in eight points as well, the triple intersection
has size four. Thus $P_3$ has twelve points in $P$ and lies in $P$.
The union has size 28. Any other minimum support outside $P$ adds
at least eight points, impossible since $x\le32$. Minimum words
span since $2^h-3>2^{h-1}-1$. Their union supports $h$ dependences,
so at least $y_h$ points of $A$ belong to $P$.

\lead{From labels to functions.}
For $A'=A\cap P$, the space $V_{A'}$ embeds in $V_A$ by padding the
character coefficients with zeros. Its dimension is at least
$y_h-h$ since its binary nullity is at most $h$. Translate the
labels to make $P$ linear. This multiplies each row by a sign depending
on its input, which disappears modulo two. In suitable dual coordinates they now depend
on five bits and have degree at most three by the same expansion.
Their support comes in pairs. Restricting to at most $v$ positions
therefore permits dimension at most $g_2(\lfloor v/2\rfloor)$ in
$V_{A'}$. Adding the codimension gives the valid bound
\[
             b_* = g_2(\lfloor v/2\rfloor)+r-(y_h-h)\quad(h\ge4).
\]

\lead{Final comparison.}
Lemma~\ref{lem:weight} with $m=62-v$ requires
\[
 \Delta=(r-L)(vr-64b_*)-r\big((x-r)(64-v)-128\big)\le0.
\]
Here is the entire finite test. For each integer $21\le v\le42$,
loop through $h,x,r$ in the displayed ranges above. Skip triples
with $(x-r)(64-v)<128$. Entries show count and minimum $\Delta$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
& $h=3$ & $h=4$ & $h=5$ & $h=6$\\
\midrule
$v=21$ & 5 / 1949 & 6 / 1148 & 6 / 579 & 4 / 10\\
$22\le v\le42$ & --- & 33 / 1064 & 56 / 706 & 49 / 348\\
\bottomrule
\end{tabular}
\end{center}
The minimum is 10 at $(v,h,x,r)=(21,6,32,26)$. This contradicts
$\Delta\le0$. The construction in
Section~\ref{sec:walsh} uses 64 channels. Section~\ref{sec:model}
gives the free split assertion.
\end{proof}

\clearpage
\section{Scope and related work}
\lead{Model and arithmetic inputs.}
T2 \cite{indices} studies optimal observations and T1 \cite{multitask}
rounds common projectors. T3 \cite{routing} supplies the Walsh family,
real curve, assignment and rational construction. The entropy
estimate in Theorem~\ref{cross} uses Feng's fixed-label crossing
result \cite{feng,atg,euclid}. Relabeling makes that example easy.
The permuted Walsh bounds use separate matrix arguments. In
particular the conditional width-59 analysis in Section~\ref{sec:global}
illustrates the saturation test. Section~\ref{sec:weighted} excludes
that width without saturation.

\lead{Matrix methods.}
Tensor blow-ups occur in noncommutative rank \cite{blowup}.
Free Khintchine inequalities control operator-valued sums of shifts
\cite{free}. Matrix concentration \cite{tropp} permits division of
the input into portions with small square sums. Here the substitutions
must be integral, match moments and preserve a low rank bound on
each network line. We use these properties together to estimate
the energy gained after modular lifting.

\lead{Shared images.}
The inequality $\dim J/R\le\dim\bar V/d$ in Lemma~\ref{lem:weight}
has the form of a subspace inequality for several linear maps
\cite{quiver}. We prove it directly for the reduced shift matrices.
The extra term charges the coordinate support of a single shift.
The support profile itself is classical \cite{hp}.

\lead{Other precision models.}
Liu \cite{liu} studies quantized products and perturbations
within a formula. Ding et al.\ \cite{ding} study weight precision
in ReLU networks. Neither bit count is interchangeable with ours.

\lead{A mixed test on the example of Section~\ref{sec:recovery}.}
At $d=16$, $q=1$, the particular lifted array of Section~\ref{sec:recovery} requires
at least 16 channels. Here is a reproducible finite certificate.
Use zero-based indices, with shift $(s,t)$ and character
$(\beta,\alpha)$ in high-to-low digit order. The constant sign is
$(-1)^{s\cdot\beta}$. For the constructed scaled raw array $A=DX$,
form
\[
 M_{ik}=\sum_{j,l=0}^{15}(j+1)^2(l+1)A_{ij,kl}.
\]
Integer elimination gives $\det M\equiv18612\pmod{65537}$
(see \texttt{verify\_recovery.py}). Each term in \eqref{routes}
gives a rank-at-most-one matrix after this contraction, so $W\ge16$.
This calculation concerns one lift. Changing representatives
can change the determinant at the odd prime.

\lead{Open questions.}
Can two banks with 63 channels recover the target at $d=64,q=1$? For the rational targets of T3, what is the modular gain
between linear and quadratic width? Can one charge the cost of
materializing a compressed input map or choosing a lift and still
obtain matching bounds? A general answer would need more than a
coefficient-grid model.
\clearpage
\clearpage
\appendix
\section{Single coordinates and scalar masks}\label{sec:mask}
Here $w=m+v$ and $\grid^\Pi$ is the relative squared error
of \eqref{grid} at fixed widths with all inputs available.
For the scalar lift $G_U$ of \cite[Section~7]{routing}, each output label
has $R^2$ copies in the valid array. Here $r\ge1$ is the order of
matched interactions, $Q>\max(d,2r-1)$ is prime and $R=Q^{r-1}$.
The two routes act on the encoded output indices. A permutation
may preserve mask pairs or mix all valid columns. Invalid columns
remain separate and their contribution to the error is nonnegative.
We use the same normalization as the vector problem after averaging
over copies. The Walsh target is \eqref{walsh}.
Let $b$ again denote fractional bits and $q$ integer bits.
Write $b'=\max(b,n)$, $\lambda=(b'+q)/(n+q)$, with $D=2^n$.
\begin{theorem}[Permuted grid scores]\label{thm:explicitgrid}
In the original grid model with arbitrary output permutations,
and in the scalar grid model with arbitrary permutations of the
valid array, the error for the explicit target is at least
\[
 \begin{cases}
 (1-w/D)_+,& b\le n,\\
 (1-2\lambda w/D-4\cdot2^{-(n+q)})_+,& b>n .
 \end{cases}
\]
In particular, when $b=O(\log d)$ and $w=o(\sqrt d)$ the error
tends to one uniformly in $q\ge1$. At $b=n$ the explicit target
is exactly on the grid and width $d$ suffices for zero error.
\end{theorem}
\begin{proof}
Use $R=1$ for the vector task. A shift $(s,t)$ occurs at $dR^2$
cells from its different characters and masks. Apply
\cite[Lemma~8.3]{routing} with the even integer $h=DR$ to each shift.
Partition each line's assigned cells into at most $DR/2$ buckets
with distinct shifts in each, placing the occurrences of each
shift in different buckets. There are at most $dDR^2$ nonempty
buckets in total.

In a bucket of size $a$ on a line of fixed second output index,
freeze the second input index and vary the first. The scaled target
columns, multiplied by $D$, are distinct signed coordinate vectors
because their shifts differ. Keep just their $a$ active rows to
obtain a signed permutation matrix $P$. For a line of fixed first
output index freeze the first input instead. In both cases the
unlifted restricted score has rank at most $w$: each term in
\eqref{routes} becomes a single outer product, as does its
counterpart on strings. For every bucket there are $d$ disjoint
choices of frozen input. These submatrices contain all nonzero
target entries and no entry is counted twice.

Write the scaled decoded submatrix as $Y=A+2^{n+q}Z$,
where $\rank A\le w$, $2^{b'-n}A$ is integral and $Z$ is integral.
If $b\le n$, the rank of $Y$ modulo two is at most $w$, by the
vanishing minors of $A$. At least $a-w$ entries of $P-Y$ are
nonzero modulo two by rank subadditivity, so
$\norm{P-Y}_F^2\ge a-w$.

\clearpage
For $b>n$ we give the minor argument explicitly, following the
determinant approach of \cite[Sections~4 and~14]{feng}.
If $\norm{P-Y}_F^2\ge a$ there is nothing to prove. Otherwise
$\norm Y_F^2\le4a$. Write $j=\rank Y$. For $j>0$ take a nonzero
minor of order $j$. Expand by columns from $A$ and $2^{n+q}Z$.
No nonvanishing term uses more than $w$ columns of $A$. Every
term therefore belongs to
\[
             2^{(n+q)j-(b'+q)w}\Z .
\]
Its sum is nonzero. If $j>2\lambda w$, the absolute minor is
at least $2^{(n+q)j/2}$. Applying the arithmetic-geometric mean
inequality to squared singular values of that submatrix gives
$j\,2^{n+q}\le\norm Y_F^2\le4a$. In either case
$j\le2\lambda w+4a\,2^{-(n+q)}$. Projecting onto the orthogonal
complement of the column space of $Y$ gives
\[
 \norm{P-Y}_F^2\ge a-j\ge
                 (1-4\cdot2^{-(n+q)})a-2\lambda w.
\]
Sum the bounds. For each frozen input the bucket sizes sum to
$d^2R^2$ when one takes that input's index value on the appropriate
side of each line. Divide by the scaled target energy $d^3R^2$.
The number of submatrices divided by this energy is at most
$d(dDR^2)/(d^3R^2)=1/D$. This proves the inequalities.
At $b=n$, use the channels of \cite[Eq.~(4)]{routing} without any lift.
\end{proof}

\lead{Which gap remains?}
Take $w=\lfloor d^{1/3}\rfloor$ and $b=q=n$. The scalar swap task
has zero error. By \cite[Theorem~8.4]{routing} the hard task has real error
$1-w/d$ and modular error between $1-w/\sqrt d$ and $1-w/d$.
The latter upper bound follows by retaining $w$ channels on the
same grid. At this precision no entry of the target needs rounding.
Section~\ref{sec:linegrid} improves the modular lower bound by
combining several coordinates at once.
\clearpage
\section{Linear modular width for the Walsh family}\label{sec:linegrid}
Fixing one input in Theorem~\ref{thm:explicitgrid} loses information:
different characters on the same shift can then differ only by a sign.
Instead, combine several input coordinates with integer coefficients.
The score still has low rank on each line. The fourth moment of the
combined target now detects the different characters.

\begin{theorem}[Modular separation by integer contractions]\label{thm:lineargrid}
Use the explicit $U$ of \eqref{walsh}, $D=2^n$, $d=D^2$,
$\lambda=(\max(b,n)+q)/(n+q)$ and $w=m+v$.
For the vector task with any output permutation, the relative
squared grid error satisfies
\[
 \boxed{\displaystyle
 \grid^\Pi(U;m,v;b,q)
 \ \ge\ 1-\sqrt{32\lambda\, w/d+16\,D\,2^{-3(n+q)/2}} .}
\]
The same estimate holds for $G_U$ with independent permutations
within each mask pair. If the permutation can mix all valid columns
of $G_U$, the estimate holds with $D$ replaced by $d$ in the last
term only.
\end{theorem}

\begin{cor}[Width exponent one]\label{cor:gridlinear}
At $n\le b=O(n)$ and any $q\ge1$, the least total width needed
for a fixed reduction $0<\eta<1$ in vector or within-mask scalar
error is $\Theta_\eta(d)$, with constants also depending on the
bound on $b/n$. For arbitrary permutations of the entire valid
scalar array this conclusion holds, in particular, for $q\ge n$.
\end{cor}
\begin{proof}
In Theorem~\ref{thm:lineargrid} the last term under the root tends to
zero. The width must be at least a positive multiple of $d$.
The $d$ channels in \cite[Eq.~(4)]{routing} have a sum on the indicated
grid. Copy them for the scalar task. At $b=q=n$ the easy scalar
task is exact with one channel, while the explicit hard task
needs linear width even after relabeling across masks.
\end{proof}

\lead{Precision convention.}
These statements concern scores on the original grid of \eqref{grid}, without the learned input map of \cite[Section~5]{routing}.
The proof uses neither bounds on intermediate factors nor a rule
for choosing representatives. The lower bound is meaningful
asymptotically and need not improve the finite bound in
Theorem~\ref{thm:explicitgrid} at small dimensions.

\clearpage
\begin{proof}[Proof of Theorem~\ref{thm:lineargrid}]
Scale each target column by $D$ and reshape it as a signed
permutation matrix $B$. Distinct labels give Frobenius-orthogonal
matrices. Work in the network order by pulling back the permutation.

\lead{Step 1. Assign cells to lines.}
Form groups of at most $d$ cells on a common row or column.
Write $S$ for the total number of cells counted with multiplicity
and $L$ for the number of nonempty groups. We require $L/S\le2/d$.
Within each group all labels must be distinct.

For the vector problem use \cite[Lemma~8.3]{routing} for each shift
with $h=D$, as in Theorem~\ref{thm:explicitgrid}. Keep the assigned
cells on each line together, without making smaller buckets.
Thus $S=d^2$, $L\le2d$, and the multiplicity of a shift within
a group is at most $D/2$. The within-mask version follows from
\cite[Theorem~7.2]{routing}.

For a global permutation of the valid scalar array use two copies
of every cell. For each label match these copies to lines with
$R$ seats per line, $R=Q^{r-1}$, by the doubled argument in
\cite[Lemma~8.3]{routing}. Each line receives at most $2dR$ copies
and at most $R$ of each label. Sort the assigned copies by label
and deal them cyclically into $2R$ groups. Each group has at most
$d$ copies and no repeated label. Here $S=2d^2R^2$ and
$L\le4dR^2$. We need no extra control of shifts in this version.

\lead{Step 2. Contract a common input.}
For each group with $a$ cells, take a vector $\xi$ of length $d$
with independent coordinates equal to $+1,-1,0$ with probabilities
$p/2,p/2,1-p$, respectively. Use $p=1/D$ for the vector assignment
and $p=1$ for the global scalar assignment. For a fixed second
output index contract the second input, giving a $d$ by $a$ target
matrix $T$ with columns $B_j\xi$. For the opposite line orientation
transpose all $B_j$ first. Apply exactly the same operation to the
scaled score. The decoded matrix has the form
\[
 Y=A+2^{n+q}Z,\qquad \rank A\le w,\qquad
        Z,\ 2^{\max(b,n)-n} A\ \text{integral}.
\]
After contraction each route term has a common vector times a
row of scalars on the line. Integrality follows because $\xi$
has integer entries.

\clearpage
\lead{Step 3. Bound the target's fourth moment.}
For $i,j$ in a group put $P=B_i^\top B_j$. Expanding by coincidence
patterns of indices gives
\begin{align*}
 \E(\xi^\top P\xi)^2
 &=p^2\big((\tr P)^2+\norm P_F^2+\tr(P^2)\big)
       +(p-3p^2)\sum_u P_{uu}^2 .
\end{align*}
Indeed the three pairings give the first bracket and the diagonal
correction replaces $3p^2$ by the fourth moment $p$.
We have $\tr P=d\mathbf1_{\{i=j\}}$ and $\norm P_F^2=d$.
The diagonal is zero unless the shifts agree, in either orientation.
In the sparse case at most $aD/2$ ordered pairs have the same shift.
In the dense case the correction is nonpositive.
Since $a\le d$, summing over all ordered pairs yields
\[
 \E\norm T_F^2=adp,\qquad
 \E\tr((T^\top T)^2)
 \le p^2(ad^2+2a^2d)+\mathbf1_{\{p<1\}}\,pdaD/2
 \le4a(dp)^2 .
\]
The last inequality uses $D^2=d$ and $p=1/D$ in the sparse case.

\lead{Step 4. Bound the rank of a decoded matrix.}
If $j=\rank Y>0$, a nonzero minor of order $j$ has modulus at least
$2^{(n+q)j-(\max(b,n)+q)w}$ by the column expansion from
Theorem~\ref{thm:explicitgrid}. If $j>4\lambda w$, the squared
geometric mean of the singular values of that minor's submatrix
is at least $2^{3(n+q)/2}$. Thus in every case
\[
 j\le4\lambda w+2^{-3(n+q)/2}\norm Y_F^2 .
\]
Let $P_Y$ project onto the column space of $Y$. Orthogonal
projection and the trace Cauchy--Schwarz inequality give
\[
 \norm T_F^2-\norm{T-Y}_F^2
 \le \norm{P_Y T}_F^2
 \le\sqrt{j\,\tr((T^\top T)^2)}.
\]
This estimate does not require the decoded matrix to have small
norm on every realization of the contraction.

\clearpage
\lead{Step 5. Sum before bounding the error.}
Let $e$ be the error of the proposed fit on the target array,
ignoring invalid strings and using the same multiplicity for
targets and errors. If $e\ge1$ we are done. The covariance of
$\xi$ is $pI$, so
\[
 \sum\E\norm T_F^2=Sdp,\qquad
 \sum\E\norm{T-Y}_F^2=eSdp,\qquad
 \sum\E\norm Y_F^2\le 4Sdp .
\]
The last estimate follows by the triangle inequality in the
direct sum of the $L^2$ spaces. Summing Step 4 and applying
Cauchy--Schwarz over groups and contractions gives
\begin{align*}
 (1-e)Sdp
 &\le \sqrt{(4\lambda w L+4Sdp\,2^{-3(n+q)/2})
                    \,4S(dp)^2},\\
 (1-e)^2 &\le 16\lambda w L/S+16dp\,2^{-3(n+q)/2}.
\end{align*}
Use $L/S\le2/d$ and the chosen $p$. This bound holds for every
permutation and fit, so it passes to the infimum.
\end{proof}

\lead{Why sparsity helps.}
A single coordinate can lose the character entirely. A dense sign
vector keeps the character, but raises the squared norm per column
to $d$ in the scaled units. At the smallest modulus that can make
the minor estimate ineffective. The sparse contraction uses only
$D=\sqrt d$ nonzeros on average. The balanced assignment of shifts
ensures that the fourth moment stays within an absolute factor
of the squared energy per column, summed over columns.

\lead{What is still open.}
This proves the width order for a fixed improvement. It does not
determine the modular error at every finite width. For unrestricted
cross-mask permutations with small $q$ the dense contraction may
also lose power.
\clearpage
\section{Rational rotations on the grid}
Take the orthogonal sequence from \cite[Theorem~9.1]{routing}.
Every reshaped column $B$ satisfies $\norm B_{\rm op}^2\le C/d$.
The full-input real lower bound applies even with learned mixing.
Here we apply the preceding contraction to the unmixed grid.
\begin{cor}[Both width lower bounds for one sequence]\label{cor:both}
Take the same rational targets $U_d$ as in \cite[Theorem~9.1]{routing}.
For $b/q$ bounded, a fixed improvement over zero in the vector
grid model with arbitrary output permutations requires $\Omega(d)$
channels. The same lower bound holds for $G_{U_d}$ with arbitrary
relabeling across the whole valid array. In particular, at
$b=q=\lceil 2\log_2 d\rceil$ the width lower bounds for these
targets are $\Omega(d)$ on the grid and $\Theta(d^2)$ over the
reals, the latter with within-mask permutations for scalar tasks.
\end{cor}
\begin{proof}
For scalars use the doubled assignment of distinct labels in
Theorem~\ref{thm:lineargrid}. For vectors take the original lines.
In either case there are $L$ groups of at most $d$ columns, with
total size $S$ and $L/S\le2/d$. Use dense independent signs, now
without the factor $D$. Orthogonality and the spectral bound give
$\tr(B_i^\top B_j)=\mathbf1_{\{i=j\}}$ and
$\norm{B_i^\top B_j}_F^2\le C/d$. These also hold for transposed
columns. Step 3 of that proof therefore gives
\[
 \E\norm T_F^2=a,\qquad
 \E\tr((T^\top T)^2)\le a+2Ca^2/d\le(1+2C)a .
\]
For decoded scores $Y=A+2^q Z$, with $2^b A$ integral, the same
minor expansion bounds $\rank Y$ by
$4(1+b/q)w+2^{-3q/2}\norm Y_F^2$.
Thus for error $e\le1$, summation as in Step 5 gives
\[
 (1-e)^2\le (1+2C)\left(8(1+b/q)w/d+4\cdot2^{-3q/2}\right).
\]
If $2^{-b}\ge2\sqrt{C/d}$, zero is already a closest grid value
to every coefficient. Otherwise $b$ must grow with $d$, so a
bounded $b/q$ forces $q$ to grow as well. The claimed grid lower
bound follows. At the displayed logarithmic precision rounding
and a dense first route give vanishing error. For the real scalar
lower bound use \cite[Theorem~7.2]{routing} on each mask pair.
\end{proof}

The easy target is $S_{ij,kl}=\delta_{il}\delta_{jk}$. The scalar comparison has exactly
matched interactions through every prescribed $r$ by
\cite[Theorem~7.1]{routing}. This corollary gives a lower bound,
not a sharp grid exponent for the rational sequence.

\clearpage
\markboth{The first useful register}{The first useful register}
\section*{A register shared across calls}
Suppose a service can reserve different resources on successive
calls. It decides before seeing the input. On any one call it
can run at most one Walsh channel and reserve at most $n+1$
bits. Charge $K$ readings, $W\in\{0,1\}$ channels and the actual
register size $B$, with shutdown at $(0,0,0)$. This models
accounting across calls. A device with a smaller physical register
cannot use this rule.

\lead{An exact three-resource formula.}
Write $\overline G$ for the best mean gain under nonnegative mean
caps $\bar K,\bar W,\bar B$. With $d=4^n$ and $D=2^n$,
\[
 \boxed{\quad \overline G=\frac1d\min
 \left\{1,\frac{\bar K}{2D},\bar W,\frac{\bar B}{n+1}\right\}.\quad}
\]
One can certify the value by pricing only the tightest resource.

\lead{The tightest resource.}
Below $B=n+1$ there is no positive gain, and shutdown cannot help
on its own. In the remaining case Proposition~\ref{single} bounds
gain by $1/d$ even with output reassignment and arbitrary modular
lifts. For $K\le 2D$ we have
\[
 H_K\le\frac{K^2}{4d^2}\le\frac{K}{2Dd}.
\]
For larger $K$ the last bound follows from $1/d$. Thus gain is
bounded separately by $1/d$, $K/(2Dd)$, $W/d$ and $B/((n+1)d)$.
Average each bound. For equality, reserve $(2D,1,n+1)$ with
probability equal to the displayed minimum and shut down otherwise.
One full block then earns $1/d$ on each active call.
\hfill$\square$

\lead{A numerical distinction.}
Take $n=4$, so $D=16$ and $d=256$. Mean caps $(16,1,5/2)$
give gain $1/512$. With hard caps every call has at most two
integer bits and earns zero. No fractional bit is used in the
mean-budget construction. It runs a five-bit reader half the time.

The ceiling $n+1$ is essential to this argument. At a finer
grid the parity bound in Proposition~\ref{single} no longer
controls all improving coefficients.

\clearpage
\section*{When the output layout is prescribed}\label{fixed:layouts}
\markboth{Fixed layouts}{Fixed layouts}
The lower bound in Theorem~\ref{thm:exact} tests one output line.
A matching construction must fit \emph{all} the lines in the given
order. We give examples on both sides at full observation, $b\ge n$.

\lead{Layouts that cost exactly $d$.}
Use the labels of \eqref{walsh} at cell $k=(t,\alpha)$,
$l=(s,\beta)$, but replace the two characters by
\[
                  \alpha+f(l),\qquad \beta+g(k)
\]
for arbitrary binary-vector-valued functions making the assignment
bijective. For instance $g=0$ allows every $f$. For each $(u,c)$
use a single second-bank channel
\[
 \left[D^{-1}(-1)^{c\cdot\beta+u\cdot f(l)}x_{s+c,u}\right]
 \left[(-1)^{u\cdot\alpha+c\cdot g(k)} y_{c,t+u}\right].
\]
The two brackets use only $l$ and only $k$, respectively. Their
product has the required sign and the sum has the required grid.
Every shift occurs at most $D<2^p$ times per line, so the lower
bound matches, even with lifts. Separate permutations of rows
and columns preserve this conclusion.

\lead{Layouts that cost more.}
For \emph{every} $n\ge1$ and $q\ge n+1$ we now construct an
assignment requiring at least $d+1$ channels, for all lifts. Put
$G=\mathbb F_2^{2n}$ and identify both input indices with $G$.
Let the second output index $l$ specify just the shift $h=(s,t)$,
and the first index $k\in G$ specify the character
$(\beta,\alpha)=L_h^\top k$. All $L_h$ are invertible binary maps.
Choose nonzero $s_*,t_*\in\mathcal G$, and write
\[
 e=(0,t_*),\qquad f=(s_*,0).
\]
Take $L_h=I$ except at $h=f$, where $L_f$ acts as multiplication
by a generator of $\mathbb F_d^\times$ in a binary basis of $G$.
This is a permutation of the output labels. Each row sees each
shift once.

\lead{Why a determinant tests both banks.}
Multiply $DX$ along $k$ by the inverse Walsh matrix
$H/d$, $H_{rk}=(-1)^{r\cdot k}$. This operation preserves both
channel counts by \eqref{routes}. The transformed array $R$ is
integral. Indeed the target transforms to an indicator, and the
lift is divisible by $2^p/d$, an even integer. To see the indicator,
write $i=(a,u)$ and $j=i+h$. The exponent in \eqref{walsh} is
$k\cdot L_h(i+(s,0))$. Thus modulo two the only entries at
$(r,h)$ are at $i=L_h^{-1}r+(s,0)$ and $j=i+h$.
\clearpage
\lead{The degree obstruction.}
Using only $h=0,e,f$, form the $d$ by $d$ matrix
\[
 M_{ir}=\sum_{j,h}R_{ij,rh}\,y_j z_h
\]
in independent scalar variables $y_j,z_h$. Each first-bank channel
is a column linear in $y$ times a row linear in $z$. The second
bank reverses these roles. Thus fewer than $d$ channels give
zero determinant. Exactly $d$ give a product of two determinants
of square matrices of linear forms, each homogeneous of total
degree $d$.

We compute the determinant over $\overline{\mathbb F}_2$.
The first two shifts give the diagonal entries
$P_i=y_i z_0+y_{i+e}z_e$. The third puts $y_{i+f} z_f$ in row
$i$ at column $L_f(i+f)$. This affine permutation has one fixed
point $a$ because $I-L_f$ is invertible. Translating by $a$
leaves a single cycle of length $d-1$ on the other points.
A determinant term must follow the whole cycle or stay on the
diagonal. Hence
\[
 \det M=(P_a+y_{a+f}z_f)
 \underbrace{\left(\prod_{i\ne a} P_i+
                    z_f^{d-1}\prod_{i\ne a} y_{i+f}\right)}_{Q}.
\]
The binomials $P_i$ are pairwise nonassociate primes. Indeed
each is primitive linear in $z_0$ with coprime coefficients,
and its $z_0$ coefficient identifies $i$. None divides a $y_j$.
As a polynomial in $z_f$, $Q$ is primitive and Eisenstein at
any $P_i$ with $i\ne a$. Its total degree is $2d-2>d$.

\lead{Why real channel weights cannot evade the test.}
If the integral determinant factored over the reals into two
degree-$d$ forms, the same coefficient equations would have
a solution over the algebraic numbers by the weak Nullstellensatz.
Take a number field containing those finitely many coefficients
and a prime over two. Divide each form by a coefficient of minimum
valuation. Both resulting forms are integral at the prime, each
with nonzero reduction. Their product has nonzero reduction
because the residue polynomial ring is a domain. The original
determinant also has a nonzero reduction by the display, so the
product of the two removed coefficients is a unit. Reducing would
factor the displayed determinant into two homogeneous degree-$d$
forms over $\overline{\mathbb F}_2$, impossible by the irreducible
factor $Q$. This rules out every width at most $d$.

The obstruction concerns a prescribed permutation and uses
$p>2n$. It leaves the optimized width at $d=64,q=1$ open.
\hfill$\square$

\end{document}